\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{tikz}

\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\Den}{D^{\mathrm{en}}_s}
\newcommand{\vb}{\bar v}
\newcommand{\Wc}{W^\circ}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\hh}{\hat h}
\newcommand{\avg}[1]{\overline{#1}}

\allowdisplaybreaks[1]

\title{Energy transfer in a three-field wave system\\ with a fast component, I:\\ sharp exponents for a class of couplings}
\author{Zhisong He\\[2pt]\small Independent researcher}
\date{24 December 2026}
\hypersetup{pdftitle={Energy transfer in a three-field wave system with a fast component, I: sharp exponents for a class of couplings},pdfauthor={Zhisong He}}
\begin{document}
\maketitle

\begin{abstract}
We consider a coupled system on the three-dimensional torus consisting of a unit-speed wave field $u$, a fast wave field $v$ of speed $s\gg1$, and a Klein--Gordon type control field $\phi$, coupled through a nonnegative potential $P(\phi,v-u)$, with $u(0)=u_t(0)=0$. We ask how much energy $E_u$ can be transferred to the slow field, uniformly over data of bounded energy. The energy does not control the spatial mean of $v$, and this zero mode drives the transfer.

If $P(\phi,W)$ behaves like $\frac12g^2\phi^2|W|^\alpha$ for large $W$, with $\frac43<\alpha\le2$, we prove that on windows of length $Ls^{-\alpha/(\alpha+2)}$, for each fixed $L>0$, the supremum of $E_u$ has the exact order $s^{-(4-\alpha)/(\alpha+2)}$, uniformly in the initial zero mode, and we determine the phase diagram in time and zero mode. For $1<\alpha\le\frac43$ the zero mode cannot raise $E_u$ above the order $t^2$. The upper bound for large zero modes rests on an angular bilinear estimate on $\Z^3$, whose dependence on the mass is sharp.

For $\alpha=2$, which includes the quartic coupling $\frac12g^2\phi^2W^2$ with self-interaction or field-dependent mass, $s^{1/2}\sup E_u$ on a window $[0,Ls^{-1/2}]$ has a limit as $s\to\infty$. The limit depends on $P$ only through $g$; for every fixed bound on the initial zero mode it is given, up to scaling, by a universal function $\hat v$ of $L$. We also give necessary conditions for attaining the sharp order. In a companion paper we show that $\hat v$ is unbounded, so that the order $s^{-1/2}$ fails on every fixed interval $[0,T]$.
\end{abstract}


\tableofcontents

\section{Introduction and main results}

\subsection{The model}
On $\T^3=(\R/2\pi\Z)^3$, $V=(2\pi)^3$, consider the real-valued system
\begin{equation}\label{eq:system}
\begin{gathered}
u_{tt}-\Delta u=P_W(\phi,W),\qquad s^{-2}v_{tt}-\Delta v=-P_W(\phi,W),\\
\phi_{tt}-\Delta\phi+m^2\phi=-P_\phi(\phi,W),\qquad W=v-u,
\end{gathered}
\end{equation}
where $m\ge0$ is fixed, $s\ge1$ is the ratio of the two wave speeds, and $P\ge0$ is a coupling potential. The conserved energy is
\begin{equation}\label{eq:energy}
H=\frac12\int_{\T^3}\Big(u_t^2+|\nabla u|^2+s^{-2}v_t^2+|\nabla v|^2+\phi_t^2+|\nabla\phi|^2+m^2\phi^2\Big)\,dx+\int_{\T^3}P(\phi,W)\,dx.
\end{equation}
Write $E_u(t)=\frac12\int(u_t^2+|\nabla u|^2)$, $\bar f=V^{-1}\int f$ for the spatial mean, $\mu(t)=\|\phi(t)\|_{L^2}$, $z(t)=\bar W(t)$ and $\Wc=W-z$. We always assume $u(0)=u_t(0)=0$, so that $z(0)=\vb(0)$. The energy \eqref{eq:energy} controls $\nabla v$ and $s^{-1}v_t$ but not $\vb$. This is why we parametrise the data by a zero-mode budget.

\medskip
\noindent\textbf{Hypothesis $(\mathrm H_\alpha)$, $1<\alpha\le2$.} $P\in C^\infty(\R^2)$, $P\ge0$, $P(0,0)=0$, $|D^2P|\le C_0(1+\phi^2+W^2)$, and for some $g\ne0$
\begin{align}
P_W&=\tfrac\alpha2g^2|W|^{\alpha-2}W\,\phi^2+R_1,&|R_1|&\le C_0\,\phi^2(1+|\phi|),\label{eq:H1}\\
P_\phi&=g^2|W|^\alpha\phi+R_2,&|R_2|&\le C_0\big(|\phi|+|\phi|^3+(|\phi|+\phi^2)|W|\big),\label{eq:H2}\\
&&|P_{WW}|&\le C_0\,\phi^2(1+|\phi|).\label{eq:H3}
\end{align}
So $P\approx\frac12g^2\phi^2|W|^\alpha$ for large $|W|$. For $\alpha<2$ the function $|W|^{\alpha-2}W$ is not smooth at $0$, but it is bounded there, and the difference is part of $R_1$. Examples are:
\begin{enumerate}[label=(E\arabic*)]
\item $\frac12g^2\phi^2W^2+\frac\lambda4\phi^4$ with $\lambda\ge0$: the quartic coupling, with or without self-interaction of $\phi$;
\item $\frac12(m_0+gW)^2\phi^2+\frac\lambda4\phi^4$ with $\lambda\ge0$: a field-dependent mass, which contains the Yukawa-type term $m_0g\,\phi^2W$;
\item $\frac12(g\phi W+\nu\phi^2)^2$;
\item $\frac12g^2\phi^2(1+W^2)^{\alpha/2}+\nu\phi^2(1+W^2)^{1/2}$ with $\nu\ge0$.
\end{enumerate}
(E1)--(E3) satisfy $(\mathrm H_2)$, and (E4) satisfies $(\mathrm H_\alpha)$ for each $1<\alpha\le2$. The case $P=\frac12g^2\phi^2W^2$ is called the \emph{model potential}.

\emph{Why this system.} The quartic interaction $\frac12g^2\phi^2W^2$ is the standard one in the theory of preheating~\cite{KLS,BTW}, where a spatially homogeneous oscillating field gives a time-dependent mass to a second field. Here the mass of $\phi$ is driven by the relative field $W=v-u$ of two waves with very different speeds. We study \eqref{eq:system} as a class of model problems and do not derive it from a particular physical theory. The question is how much of the energy stored in the fast field and in $\phi$ can leak into the slow field $u$. Limit theorems for $s\to\infty$ usually concern data that are bounded in high Sobolev norms uniformly in $s$. The energy alone allows data that concentrate as $s\to\infty$, and these turn out to be the worst ones (Section~\ref{sec:necessary}). The mechanism is that the energy does not control the spatial mean of the fast field, which behaves like one particle with inertia $V/s^2$ and can be driven to a size that grows with $s$ within a short time.

\subsection{Data classes}
Fix $H_*>0$ and $M_*>0$. For $Z\in[0,\infty]$, let $D_s(Z)$ be the set of smooth initial data satisfying
\begin{equation}\label{eq:class}
u_0=u_1=0,\qquad H\le H_*,\qquad \|\phi_0\|_2\le M_*,\qquad |\vb_0|\le Z;
\end{equation}
the data may depend on $s$. If $m>0$ then $\|\phi_0\|_2\le\sqrt{2H_*}/m$ automatically and one may take $M_*=\sqrt{2H_*}/m$; if $m=0$, $M_*$ is an independent budget. Set
\[
E_s(t;Z)=\sup_{d\in D_s(Z)}E_u(t;d).
\]
The data used for lower bounds may depend on $(s,t)$. Unless stated otherwise, constants $C,c$ depend only on $(\alpha,g,m,C_0,H_*,M_*)$, on finitely many derivatives of $P$ on compact sets, and on the torus, and not on $s,t,Z$ or the data.

\subsection{Notation}
$A\lesssim B$ means $A\le CB$ and $A\asymp B$ means $A\lesssim B\lesssim A$, with constants as above. $\|\cdot\|_p$ is the $L^p(\T^3)$ norm; norms of the concentration profiles $f,h$ are taken on $\R^3$. $|D|=\sqrt{-\Delta}$. We use Fourier coefficients $\hat f_k=(2\pi)^{-3/2}\int fe^{-ik\cdot x}$, so that $\|f\|_2=\|\hat f\|_{\ell^2}$. We write $F=P_W(\phi,W)$ for the source of $u$, $[z]=|z|^{\alpha-2}z$ (with $[0]=0$), $\kappa=\frac\alpha2g^2$, and
\begin{equation}\label{eq:exponents}
\gamma=\frac{3\alpha-4}2,\qquad \omega=\frac\alpha{\alpha+2},\qquad \varsigma=\frac{4-\alpha}{\alpha+2}.
\end{equation}
For $\alpha=2$ these are $\gamma=1$ and $\omega=\varsigma=\frac12$.

\subsection{Main results}
\begin{theorem}[Upper bounds]\label{thm:up}
Assume $(\mathrm H_\alpha)$ with $\frac43<\alpha\le2$.
\begin{enumerate}[label=(\alph*)]
\item For all $s\ge1$, $d\in D_s(\infty)$ and $0\le t\le1$,
\[
E_u(t;d)\le C\big(t^2(1+|\vb_0|^\gamma)+s^\gamma t^{2+\gamma}\big).
\]
\item\emph{(Large zero mode.)} There is $K$ such that for $s\ge1$, $0<t_1\le1$ and $d\in D_s(\infty)$ with $|\vb_0|\ge K\max(1,st_1)$,
\[
\sup_{0\le t\le t_1}E_u(t;d)\le C\big(|\vb_0|^{-(4-\alpha)/2}+t_1^2\big).
\]
\item\emph{(Sharpness of (b).)} There are $a,\tau_0,C_2,c>0$ such that for $Z\ge C_2s^{2/(\alpha+2)}$ and $\tau_0(a/Z)^{\alpha/2}\le t_1\le\min\big(Z/(Ks),Z^{-(4-\alpha)/4}\big)$,
\[
cZ^{-(4-\alpha)/2}\le\sup\Big\{\sup_{0\le t\le t_1}E_u(t;d):\ d\in D_s(\infty),\ |\vb_0|=Z\Big\}\le CZ^{-(4-\alpha)/2}.
\]
\end{enumerate}
\end{theorem}
For $\alpha=2$, part (c) gives an inverse law $Z^{-1}$ for the supremum at prescribed initial modulus $Z$ in its stated time range.

\begin{theorem}[Phase diagram and sharp exponent]\label{thm:phase}
Assume $(\mathrm H_\alpha)$ with $\frac43<\alpha\le2$, and let
\[
\Lambda(t,Z)=t^2+s^\gamma t^{2+\gamma}+t^2\min\big(Z,t^{-2/\alpha}\big)^\gamma .
\]
\begin{enumerate}[label=(\alph*)]
\item There are $c,C,c_*,s_0>0$ such that for $s\ge s_0$, $0<t\le c_*s^{-\omega}$ and all $Z\in[0,\infty]$,
\[
c\,\Lambda(t,Z)\le E_s(t;Z)\le C\,\Lambda(t,Z).
\]
\item\emph{(Critical window.)} For every fixed $L>0$ there are $c_L,C_L,s_L>0$ such that for $s\ge s_L$ and all $Z\in[0,\infty]$,
\[
c_L\,s^{-\varsigma}\le\sup_{d\in D_s(Z)}\ \sup_{0\le t\le Ls^{-\omega}}E_u(t;d)\le C_L\,s^{-\varsigma},\qquad\varsigma=\frac{4-\alpha}{\alpha+2}.
\]
\end{enumerate}
\end{theorem}
Here $Z=\infty$ means that there is no restriction on the initial zero mode. For $\alpha=2$, $\Lambda(t,Z)=t^2+st^3+t\min(1,tZ)$ and the exponent is $\frac12$.

\begin{figure}[!b]
\centering
\begin{tikzpicture}[scale=1]
\draw[->] (0,0)--(7,0) node[right]{$\log t$};
\draw[->] (0,0)--(0,6.6) node[above]{$\log Z$};
\draw[dashed] (5.4,0)--(5.4,6.4) node[above]{\small $t=s^{-\omega}$};
\draw[thick] (3,6.4)--(5.4,4) node[pos=0.45,below left]{\small $Z=t^{-2/\alpha}$};
\draw[thick] (2.4,1)--(5.4,4) node[pos=0.55,below right]{\small $Z=st$};
\draw[thick] (0,1)--(2.4,1) node[pos=0.5,above]{\small $Z=1$};
\draw[dotted] (2.4,0)--(2.4,1);
\node[below] at (2.4,0){\small $s^{-1}$};
\node[below] at (5.4,0){\small $s^{-\omega}$};
\node at (1.2,0.5){\small $t^2$};
\node[right] at (5.5,5.4){\small $t^{(4-\alpha)/\alpha}$};
\draw[->,thin] (5.5,5.3)--(4.9,5.1);
\node at (1.7,3.2){\small $t^2Z^\gamma$};
\node at (4.1,0.9){\small $s^\gamma t^{2+\gamma}$};
\node[left] at (0,4){\small $s^{2/(\alpha+2)}$};
\node[left] at (0,1){\small $1$};
\draw (-0.08,4)--(0.08,4);
\end{tikzpicture}
\caption{Schematic phase diagram of Theorem~\ref{thm:phase} ($s$ fixed, log--log scale, constants omitted, drawn for $\alpha=2$): order of $E_s(t;Z)$ in each region. The lines $Z=st$ and $Z=t^{-2/\alpha}$ meet at the right end $t=s^{-\omega}$ of the critical window. For $t\lesssim s^{-1}$ the order is $t^2$ only for $Z\lesssim1$ and $t^2Z^\gamma$ for $1\lesssim Z\le t^{-2/\alpha}$; the line $Z=t^{-2/\alpha}$ continues to the left above the picture. The diagram is proved for $t\le c_*s^{-\omega}$.}
\label{fig:phase}
\end{figure}

\begin{proposition}[Threshold]\label{prop:thr}
Assume $(\mathrm H_\alpha)$ with $1<\alpha\le\frac43$. Then $E_u(t;d)\le Ct^2$ for all $s\ge1$, $d\in D_s(\infty)$ and $0\le t\le1$.
\end{proposition}
For $t\le C_1/s$ and $s$ large this order is attained, by Proposition~\ref{prop:short}. As $\alpha$ decreases from $2$ to $\frac43$, the exponent $\varsigma$ increases from $\frac12$ to $\frac45$, which equals $2\omega$ at $\alpha=\frac43$: there the zero-mode terms merge with $t^2$.

The next result identifies the constant in the window for $\alpha=2$. We use the \emph{effective system}
\begin{equation}\label{eq:ES}
U_{\tau\tau}-\Delta U=g^2b\Phi^2,\qquad \Phi_{\tau\tau}-\Delta\Phi+g^2b^2\Phi=0,\qquad Vb''=-g^2bN,\qquad N=\|\Phi\|_{L^2(\R^3)}^2,
\end{equation}
on $\R^3$, with $U(0)=U_\tau(0)=0$ and effective energy
$\cH=\frac12\int_{\R^3}(\Phi_\tau^2+|\nabla\Phi|^2+g^2b^2\Phi^2)\,dy+\frac V2b'^2$, which is conserved by the $(\Phi,b)$ subsystem. For $H>0$ and $\zeta\in[0,\infty]$ let
\begin{equation}\label{eq:varprob}
\cV(L;H,\zeta)=\sup\Big\{\sup_{0\le\tau\le L}\cE_U(\tau)\ :\ (\Phi_0,\Phi_1,b_0,b_1)\in H^1\times L^2\times\R^2,\ \cH\le H,\ |b_0|\le\zeta\Big\},
\end{equation}
where $\cE_U=\frac12\int(U_\tau^2+|\nabla U|^2)\,dy$.

\begin{theorem}[Universal window limit, $\alpha=2$]\label{thm:limit}
Assume $(\mathrm H_2)$ and fix $L>0$.
\begin{enumerate}[label=(\alph*)]
\item If $Z=Z(s)\in[0,\infty]$ with $s^{-1/2}Z(s)\to\zeta\in[0,\infty]$ (in particular $\zeta=0$ for every fixed finite $Z$, and $\zeta=\infty$ for $Z\equiv\infty$), then
\[
\lim_{s\to\infty}s^{1/2}\sup_{d\in D_s(Z)}\sup_{0\le t\le Ls^{-1/2}}E_u(t;d)=\cV(L;H_*,\zeta),
\]
and $\cV(L;H_*,\infty)=\lim_{\zeta\to\infty}\cV(L;H_*,\zeta)<\infty$.
\item The limit depends on $P$ only through $g$. It does not depend on $R_1$, $R_2$, $m$ or $M_*$, and for fixed finite $Z$ it does not depend on $Z$.
\item (Universal form.) There is a nondecreasing function $\hat v:(0,\infty)\to(0,\infty)$, independent of all parameters, such that
\[
\cV(L;H,0)=|g|^{3/2}V^{1/4}H^{7/4}\ \hat v\big((g^2H/V)^{1/4}L\big),
\]
and there are absolute constants $c,C,\ell_0>0$ with $\hat v(\ell)\le C\ell^3$ for all $\ell>0$ and $\hat v(\ell)\ge c\ell^3$ for $0<\ell\le\ell_0$.
\end{enumerate}
\end{theorem}

\begin{remark}[Beyond the critical window]\label{rem:companion}
In the companion paper~\cite{PaperII} we prove $\hat v(\ell)\ge c\,\ell^{1/2}$ for $\ell\ge1$ \cite[Theorem~1.2]{PaperII}. Hence, under $(\mathrm H_2)$, $s^{1/2}\sup_{d\in D_s(Z)}\sup_{t\le T}E_u\to\infty$ for every $T>0$ and every $Z$: for fixed $L$ and large $s$ we have $Ls^{-1/2}\le T$, so by Theorem~\ref{thm:limit} the lower limit is at least $\cV(L;H_*,0)$, and this is unbounded in $L$. For the model potential one has the quantitative bound $\sup_{t\le T}E_u\ge c\,s^{-17/36}$ \cite[Corollary~1.4]{PaperII}. Nothing in the present paper depends on these results.
\end{remark}

\begin{remark}\label{rem:regimes}
(i) \emph{The range of $\alpha$.} The bound $\alpha\le2$ enters through $\phi^2|\Wc|^{\alpha-1}\in L^2$, which follows from the energy only if $\alpha\le2$. For $2<\alpha<4$ the same scaling suggests the exponent $(4-\alpha)/(\alpha+2)$, which tends to $0$ at the energy-critical value $\alpha=4$; a proof would need space--time estimates for $\Wc$ that are uniform in $s$.
(ii) \emph{Excluded terms.} Terms depending on $W$ alone, such as $W^2$ or $W^4$, are excluded by \eqref{eq:H1}. They give the zero mode a restoring force of size $s^2$, the energy then bounds $|z|$, and the mechanism disappears.
\end{remark}

\begin{corollary}[Energy space]\label{cor:energyspace}
Assume $(\mathrm H_\alpha)$ and $\phi P_\phi+WP_W\ge0$ (this holds for (E1), (E3) and (E4), but not in general for (E2)). Relax smoothness in \eqref{eq:class} to $(u_0,v_0,\phi_0)\in(H^1)^3$, $(u_1,v_1,\phi_1)\in(L^2)^3$, keeping all budgets, and call the resulting class $\Den(Z)$. Energy solutions with data in this class exist and are unique, and for every $s\ge1$, $t\ge0$, $\sup_{\Den(Z)}E_u(t)=E_s(t;Z)$.
\end{corollary}

\subsection{Further results}
In Section~\ref{sec:necessary} we show, for $\alpha=2$, what a family of solutions must do in order to attain the order $s^{-1/2}$: on a fixed proportion of the window, $|z|\asymp s^{1/2}$, $\mu\asymp s^{-1/2}$, and a set of measure $O(s^{-3/2})$ carries a fixed amount of $\int|\phi|^6$ (Proposition~\ref{prop:joint}). In particular $\phi$ must concentrate, and the order is not attained by solutions that stay bounded in $L^p$ for some $p>6$. In Section~\ref{sec:geom} we compare with other geometries for the model potential: on $\T^1$, $\T^2$ and $\R^3$ no term growing with $s$ appears for $t\le1$, so the critical window is an effect of the finite inertia of the zero mode in three dimensions.

For the threshold range, the proof of Proposition~\ref{prop:thr} splits the torus according to the relative size of $|W|$ and $|\phi|$, because the bound $|z|^{\alpha/2}\mu\le C$ can fail under $(\mathrm H_\alpha)$ if $\alpha<\frac43$ (see the end of Section~\ref{sec:elem}). Corollary~\ref{cor:angularsharp} shows that the mass exponent in the angular estimate is optimal.

\subsection{Strategy}
\emph{Upper bounds.} For $\alpha\ge4/3$ the starting point is the inequality $|z|^{\alpha/2}\mu\le C$ (Lemma~\ref{lem:pointwise}): the zero mode and the mass of the control field cannot both be large. By interpolation the main source $\kappa[z]\phi^2$ is bounded in $L^2$ by $C|z|^{\alpha-1}\mu^{1/2}\le C|z|^{\gamma/2}$, and together with $|z(t)-z(0)|\le Cst$ this gives Theorem~\ref{thm:up}(a). The sign of $\gamma$ explains the threshold $\alpha=\frac43$.

For large $|z_0|$ this bound is not sharp, and Theorem~\ref{thm:up}(b) is the main step of the paper. There $\phi$ is a Klein--Gordon field of large mass $M\approx|g||z|^{\alpha/2}$, and we integrate by parts in time in the Duhamel integral for $u$. A pair of frequencies $(p,q)$ of $\phi$ that produces the frequency $k$ of $u$ has the phase derivative $\varphi=\pm|k|-(\Omega_p\pm\Omega_q)$, $\Omega_p=(|p|^2+M^2)^{1/2}$, and everything reduces to the bilinear estimate
\[
\sum_{p,q}\frac{a_p\,b_q\,c_{k(p,q)}}{\Omega_p\,\Omega_q\,|\varphi|}\le CM^{-3/2}\|a\|\|b\|\|c\|
\]
(Lemma~\ref{lem:bilin}). The power $M^{-3/2}$ is what one gets from $|p|,|q|\lesssim M$, where $|\varphi|\gtrsim|k|$. The difficulty is in high frequencies: if $|p|\sim|q|\sim Q\gg M$ and $p,q$ are nearly parallel to $k$, then $|\varphi|$ can be as small as $|k|M^2/Q^2$, and a bound that uses only this size diverges as $Q\to\infty$. The estimate holds because such pairs lie in a cone of opening $M/Q$, and we have to count the lattice points in these cones. With $M^{-3/2}$ and $|z|^{\alpha/2}\mu\le C$, the boundary terms are $\lesssim|z_0|^{\alpha-1}|z_0|^{-3\alpha/4}=|z_0|^{-(4-\alpha)/4}$, which is the square root of the bound in (b).

\emph{Lower bounds.} The $t^2$ term comes from data for which $\phi_0$, $v_0$ and $v_1/s$ are independent of $s$; at $t\asymp s^{-1}$ a possible cancellation over a full period is excluded by comparing two sets of data. The term $s^\gamma t^{2+\gamma}$ comes from the zero mode $z\approx\beta st$ excited by the initial fast velocity $\beta s$, together with a control field concentrated at scale $r\asymp(st)^{-\alpha/2}$. The term $t^2Z^\gamma$ comes from an initial zero mode $Z$ and a control field concentrated at scale $r\asymp Z^{-\alpha/2}$. In both cases a zero mode of size $r^{-2/\alpha}$ acts on a control field of mass $r$ concentrated at scale $r$; the point of the proof is that the reaction of the control field on $z$ stays small up to the critical time.

\emph{The limit.} For $\alpha=2$ the rescaling $t=s^{-1/2}\tau$, $x=s^{-1/2}y$ maps \eqref{eq:system} to a system on a torus of size $2\pi s^{1/2}$ that differs from \eqref{eq:ES} only by terms that are small, for bounded $N(0)$ and $b(0)$, by the conserved energy (Lemma~\ref{lem:rescale}). In particular the lower-order terms $R_1,R_2$ disappear in the limit. This settles data with bounded $N$ and $b$. If $N$ is large, then $b$ is small by the energy and the transfer is small; if $b$ is large, the transfer is small by Theorem~\ref{thm:up}(b).

\subsection{Related work}
\emph{Fast singular limits.} As $s\to\infty$, \eqref{eq:system} is a fast singular limit of a hyperbolic system, with initial data that are in general not well prepared. The classical theory~\cite{KlainermanMajda,Schochet94,Grenier} treats uniform existence and convergence to the limit equation; on periodic domains, resonances among fast waves produce averaged terms in the limit~\cite{Schochet94}, and multi-scale versions are in~\cite{CJS}. Our question concerns a supremum over an energy class that allows concentrating data. Theorem~\ref{thm:limit} is a convergence result of a different kind: the limit is taken in the \emph{critical} scaling, where the fast field's zero mode acquires an $O(1)$ inertia, and it identifies a sharp constant.

\emph{Zakharov-type systems and non-relativistic limits.} Structurally closest are singular limits of Zakharov-type systems~\cite{SchochetWeinstein,OzawaTsutsumi,MN08}. On tori, solutions of the Klein--Gordon--Zakharov system cannot be approximated by the naive Klein--Gordon limit~\cite{DSS}, because of the spatial mean of the fast field; in an abstract framework covering the Klein--Gordon--Zakharov, Dirac--Klein--Gordon and polaron systems, regular limit systems are valid on time scales of order one~\cite{BSSZ}; the subsonic limit of the periodic Zakharov system is in~\cite{Kishimoto,TaracaSchneider}, optimal rates for the non-relativistic limit of the Klein--Gordon--Zakharov system are in~\cite{LuZheng}, and optimal rates for the subsonic limit of the three-dimensional Zakharov system in~\cite{JiaShenWu}. For large zero mode, $\phi$ is a massive Klein--Gordon field, which connects with non-relativistic limit theory~\cite{MNO,MN02,Nakanishi02}. Unlike these works, our target quantity is the worst-case energy of the slow field over a data class, not the error between two evolutions; moreover, the coupling in~\cite{MN08} contains the derivative term $\Delta|E|^2$, whereas ours contains no derivatives and comes from a nonnegative potential. This difference matters for the mechanism: in the Klein--Gordon--Zakharov system the source of the fast field is a Laplacian, so its spatial mean evolves freely and is not driven by the other field, and our results do not apply there.

\emph{Normal forms.} The time integration by parts of Section~\ref{sec:beyond} is formally Shatah's normal form method~\cite{Shatah}, and a simple instance of the ``time resonance'' side of the space-time resonance method~\cite{GMS}. Non-resonance of quadratic wave--Klein--Gordon interactions is key to global solutions on $\R^3$~\cite{Georgiev,IonescuPausader}, and of Klein--Gordon systems with different speeds~\cite{Germain}. A difference of speeds also helps local well-posedness of the Klein--Gordon--Zakharov system in the energy space~\cite{OTT}; there the speeds are fixed. Our setting differs in that only a finite time window is needed; the mass $M$ is a large parameter and the phase bounds must be uniform in $M$; and the boundary terms are controlled not by decay but by the pointwise constraint $|z|^{\alpha/2}\mu\le C$.

\emph{Parametric resonance.} In the effective system the oscillation of the zero mode modulates the mass of $\Phi$ uniformly in space; this is the parametric resonance mechanism of preheating theory~\cite{KLS,BTW}. Its consequences on long windows are studied in~\cite{PaperII}.

We are not aware of earlier results that determine the order in $s$ of the energy transferred to the slow component of such a system, uniformly over an energy class, or its dependence on the growth of the coupling.

\section{Preliminaries}\label{sec:prelim}
Throughout this section $(\mathrm H_\alpha)$ holds with $1<\alpha\le2$. We put $B_E=\sqrt{2H_*}$ and $D_0=2B_EV^{-1/2}$. For $r\in(0,1]$ let $\T_r=(\R/2\pi r^{-1}\Z)^3$.

\subsection{Well-posedness}
\begin{lemma}\label{lem:gwp}
For each fixed $s\ge1$, smooth data give global smooth solutions, and $H$ is conserved.
\end{lemma}
\begin{proof}
By the bound on $D^2P$ and $H^1\hookrightarrow L^6$,
\[
\|DP(X)-DP(Y)\|_2\le C(1+\|X\|_6^2+\|Y\|_6^2)\|X-Y\|_{H^1},\qquad X,Y\in H^1(\T^3;\R^2),
\]
so local solutions in the energy space exist by contraction. The nonlinear terms in the energy identity add up to $-\int\partial_tP$, so $H$ is conserved. Together with $\|v(t)\|_2\le\|v_0\|_2+st\sqrt{2H}$ and the same bounds with speed one for $u,\phi$, this controls the energy norm on finite intervals. The equations differentiated once have forcing bounded in $L^2$ by $C(1+\|(\phi,W)\|_6^2)\|\nabla(\phi,W)\|_{H^1}$, so Gronwall's inequality gives $H^2\times H^1$ bounds; as $H^2\hookrightarrow L^\infty$, higher regularity follows in the standard way (cf.~\cite{Jorgens}).
\end{proof}

\begin{proposition}[Energy solutions and budget-preserving approximation]\label{prop:energysol}
For data in $X=(H^1)^3\times(L^2)^3$ the system \eqref{eq:system} has a unique global energy solution in $C([0,\infty);X)$ (in the sense of Duhamel's formula); it conserves $H$ and depends continuously on the data in $C([0,T];X)$ for every $T$. If $\phi P_\phi+WP_W\ge0$, every $d\in\Den(Z)$ is a limit in $X$ of data in $D_s(Z)$, and Corollary~\ref{cor:energyspace} holds.
\end{proposition}
\begin{proof}
Existence, uniqueness, continuous dependence and conservation of $H$ follow from the local Lipschitz bound and the energy bound as in Lemma~\ref{lem:gwp}, by approximation with smooth data; note that $\int P$ is continuous on $H^1$.

For the approximation within the budgets, let $S_\eps=e^{\eps\Delta}$ act on all components of $d\in\Den(Z)$. It preserves $u_0=u_1=0$ and the means and contracts $L^2$ norms, but it may increase $\int P$. We compensate by a factor $\lambda\le1$. By assumption $\lambda\mapsto P(\lambda\phi,\lambda W)$ is nondecreasing, so if $Q(d)$ is the quadratic part of the energy,
\[
H(\lambda d)\le\lambda^2Q(d)+\int P=H(d)-(1-\lambda^2)Q(d),\qquad0\le\lambda\le1 .
\]
If $Q(d)>0$ and $\lambda<1$, this is strictly less than $H_*$, and since $S_\eps d\to d$ in $X$, also $H(\lambda S_\eps d)\le H_*$ for small $\eps$. Hence there are $\lambda_\eps\to1$ with $\lambda_\eps S_\eps d\in D_s(Z)$, and $\lambda_\eps S_\eps d\to d$ in $X$. If $Q(d)=0$, then $d$ is constant and already smooth. By continuous dependence at fixed $s,t$, $\sup_{\Den(Z)}E_u(t)\le E_s(t;Z)$; the converse is trivial.
\end{proof}

\subsection{Pointwise energy facts}
\begin{lemma}\label{lem:pointwise}
Assume $(\mathrm H_\alpha)$ with $\frac43\le\alpha\le2$. Let $d\in D_s(\infty)$ and $0\le t,t'\le1$. Then
\begin{enumerate}[label=(P\arabic*)]
\item $\mu\le M_*+B_E$, $\|\phi_t\|_2\le B_E$, $|\mu(t)-\mu(t')|\le B_E|t-t'|$, and $\|\phi\|_6+\|\Wc\|_6\le C$;
\item $\int\phi^2|W|^\alpha\le C$ and $|z|^{\alpha/2}\mu\le C$;
\item $|z'|\le D_0s$, hence $|z(t)-z(0)|\le D_0st$;
\item $\|F-\kappa[z]\phi^2\|_2\le C$ and $\|F\|_2\le C(1+|z|^{\alpha-1}\mu^{1/2})$; moreover $\|F\|_2\le C(1+|z|^{\gamma/2})$ for $|z|\ge1$, with $\|F\|_2\le C$ for $|z|\le1$;
\item $\sqrt{2E_u(t)}\le\int_0^t\|F\|_2$;
\item $z''=-(1+s^2)\avg F$ and $|\avg F|\le C(|z|^{\alpha-1}\mu^2+\mu^{3/2})$;
\item if $M^2=m^2+g^2|z|^\alpha$, then $G:=\phi_{tt}-\Delta\phi+M^2\phi$ satisfies $\|G\|_2\le C(1+|z|\mu^{1/2})\le C(1+|z|^{(4-\alpha)/4})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(P1), (P3) and (P5) follow from the energy bound, Sobolev's inequality (for the mean-zero function $\Wc$: $\|\Wc\|_6\le C\|\nabla\Wc\|_2$), $|z'|\le V^{-1/2}(\|v_t\|_2+\|u_t\|_2)$ and $\frac{d}{dt}E_u=\langle u_t,F\rangle$.

(P2). Integrating \eqref{eq:H1} in $W$ and using $P(\phi,0)\ge0$,
\[
P(\phi,W)\ge\tfrac12g^2\phi^2|W|^\alpha-C_0\phi^2(1+|\phi|)|W| .
\]
We absorb the last term. By Young's inequality it is at most $\frac14g^2\phi^2|W|^\alpha+C(\phi^2+|\phi|^{2+\alpha'})$ with $\alpha'=\alpha/(\alpha-1)$, and $2+\alpha'\le6$ exactly when $\alpha\ge\frac43$. Since $\int P\le H_*$, this bounds $\int\phi^2|W|^\alpha$. To pass from $W$ to $z$, note $\alpha/2\le1$, so
\[
|z|^{\alpha/2}\mu\le\big\||W|^{\alpha/2}\phi\big\|_2+\big\||\Wc|^{\alpha/2}\phi\big\|_2\le C+\|\phi\|_2+\|\Wc\|_6\|\phi\|_3\le C .
\]

(P4). Since $0<\alpha-1\le1$, $|[W]-[z]|\le2|\Wc|^{\alpha-1}\le2(1+|\Wc|)$. Hence
\[
\|F-\kappa[z]\phi^2\|_2\le C\big(\|\phi\|_4^2+\|\phi\|_6^3+\|\phi\|_6^2\|\Wc\|_6\big)\le C .
\]
For the main term, $\|\phi\|_4^2\le\mu^{1/2}\|\phi\|_6^{3/2}\le C\mu^{1/2}$, and we trade $\mu$ for $|z|$ by (P2): for $|z|\ge1$,
\[
|z|^{\alpha-1}\mu^{1/2}=|z|^{\alpha-1-\frac\alpha4}\big(|z|^{\alpha/2}\mu\big)^{1/2}\le C|z|^{(3\alpha-4)/4}=C|z|^{\gamma/2} .
\]
At $\alpha=4/3$ the exponent is zero. For $|z|\le1$ use $|z|^{\alpha-1}\mu^{1/2}\le C$ directly.

(P6). Averaging the equations of $u$ and $v$ gives the identity. As in (P4), $|\avg F|\le C|z|^{\alpha-1}\mu^2+C\int\phi^2(1+|\phi|+|\Wc|)$, and interpolation between $L^2$ and $L^6$ bounds the integral by $C\mu^{3/2}$.

(P7). We have $G=-g^2(|W|^\alpha-|z|^\alpha)\phi-R_2$. From $\big||W|^\alpha-|z|^\alpha\big|\le C(|z|^{\alpha-1}|\Wc|+|\Wc|^\alpha)$ and $|W|\le|z|+|\Wc|$ in \eqref{eq:H2},
\[
\|G\|_2\le C|z|^{\alpha-1}\|\Wc\|_6\|\phi\|_3+C|z|\big(\|\phi\|_2+\|\phi\|_4^2\big)+C\le C\big(1+|z|\mu^{1/2}\big),
\]
because $|z|^{\alpha-1}\le1+|z|$. Again by (P2), $|z|\mu^{1/2}=|z|^{1-\frac\alpha4}(|z|^{\alpha/2}\mu)^{1/2}\le C|z|^{(4-\alpha)/4}$.
\end{proof}

\section{The elementary upper bound and the threshold}\label{sec:elem}
\begin{proof}[Proof of Theorem~\ref{thm:up}(a)]
Insert (P4) and $|z(q)|\le|z_0|+D_0sq$ from (P3) into (P5). Since $0<\gamma/2\le\frac12$,
\[
\sqrt{2E_u(t)}\le C\int_0^t\big(1+|z_0|^{\gamma/2}+(sq)^{\gamma/2}\big)dq\le C\big(t+|z_0|^{\gamma/2}t+s^{\gamma/2}t^{1+\gamma/2}\big);
\]
square this.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:thr}]
For $1<\alpha\le4/3$, the energy and the initial mass budget give
$\|\phi\|_2\le M_*+B_E$ and $\|\nabla\phi\|_2\le B_E$ on $[0,1]$.
Thus $\|\phi\|_p\le C$ for $2\le p\le6$. At each time put
\[
 A=\{x:\ |W|^{\alpha-1}\ge 4C_0(1+|\phi|)/g^2\}.
\]
Integrating \eqref{eq:H1} from $0$ to $W$ in either direction gives
$P\ge g^2\phi^2|W|^\alpha/2-C_0\phi^2(1+|\phi|)|W|$.
On $A$ the last term costs at most half the leading term. Since $P\ge0$ also on the complement, $\int_A\phi^2|W|^\alpha\le4H_*/g^2$.
Now $0<2\alpha-2\le\alpha/2$, so Cauchy--Schwarz yields
\[
 \int_A|\phi|^4|W|^{2\alpha-2}
 \le\|\phi\|_4^4+
 \left(\int_A\phi^2|W|^\alpha\right)^{1/2}
 \left(\int_A|\phi|^6\right)^{1/2}\le C .
\]
On $A^c$ the same integrand is bounded by $C(|\phi|^4+|\phi|^6)$ pointwise. Together with $\|R_1\|_2\le C(\|\phi\|_4^2+\|\phi\|_6^3)$ this proves $\|P_W\|_2\le C$. Hence $\sqrt{2E_u(t)}\le\int_0^t\|P_W(q)\|_2\,dq\le Ct$.
\end{proof}

For $\alpha<\frac43$ the splitting cannot be replaced by the bound $|z|^{\alpha/2}\mu\le C$. Let $\eta$ be a smooth cut-off with $\eta=1$ on $[0,1]$ and $\eta=0$ on $[2,\infty)$. The potential
\[
P=\tfrac12g^2\phi^2(1+W^2)^{\alpha/2}\,\eta\big(\phi^2(1+W^2)^{1-\alpha}\big)
\]
satisfies $(\mathrm H_\alpha)$, since $|W|^{\alpha-1}\lesssim1+|\phi|$ where $\eta\ne1$. Let $W\equiv z$ be a large constant, and let $\phi$ be equal to $2|z|^{\alpha-1}$ on a ball of radius $|z|^{-(5\alpha-4)/4}$ and drop to $0$ in a layer of width $|z|^{-\alpha/2}$. Then $P=0$ on the ball, the energy is $O(1)$, and $|z|^\alpha\mu^2\asymp|z|^{(4-3\alpha)/4}\to\infty$.

\section{Large zero mode}\label{sec:beyond}
In this section we prove Theorem~\ref{thm:up}(b); part (c) is proved in Section~\ref{ssec:sharp}. We integrate by parts in time in the Duhamel integral for $u$.

\subsection{Modulated variables and phases}
Let $M(t)>0$ be a $C^1$ function and let $\phi$ solve $\phi_{tt}-\Delta\phi+M(t)^2\phi=G$.
\begin{lemma}[Modulated variables]\label{lem:modulated}
Let $\Omega_k(t)=\sqrt{|k|^2+M(t)^2}$, $\theta_k=\int_0^t\Omega_k$, and $w_k=e^{i\theta_k}(\hat\phi_k+i\Omega_k^{-1}\hat\phi_k')$. Then
\[
\hat\phi_k=\tfrac12\big(e^{-i\theta_k}w_k+e^{i\theta_k}\overline{w_{-k}}\big),\qquad
w_k'=ie^{i\theta_k}\Big(\Omega_k^{-1}\hat G_k-\frac{\Omega_k'}{\Omega_k^2}\hat\phi_k'\Big).
\]
Moreover $\|\Omega w\|_{\ell^2}\le C(\|\nabla\phi\|_2+M\mu+\|\phi_t\|_2)$ and $\|\Omega w'\|_{\ell^2}\le\|G\|_2+\frac{|M'|}M\|\phi_t\|_2$.
\end{lemma}
\begin{proof}
Differentiate and use $\hat\phi_k''=-\Omega_k^2\hat\phi_k+\hat G_k$, $\hat\phi_{-k}=\overline{\hat\phi_k}$ and $|\Omega_k'|/\Omega_k=M|M'|/\Omega_k^2\le|M'|/M$.
\end{proof}
Inserting the first identity, for $k\ne0$ and a $C^1$ function $\lambda(t)$ we get
\begin{equation}\label{eq:expansion}
\widehat{(\lambda\phi^2)}_k(t)=\sum_\sigma\sum_pA_\sigma(t;k,p)\,e^{-i\Theta_\sigma(t;k,p)},\qquad |A_\sigma|\le C|\lambda|\,|w_{\pm p}|\,|w_{\pm(k-p)}|,
\end{equation}
where $\sigma$ ranges over three types: sum type $\Theta=\theta_p+\theta_{k-p}$ and its conjugate, and difference type $\Theta=\theta_p-\theta_{k-p}$. We compute the energy with the complex variable $\mathfrak u=u_t+i|D|u$. Since $u$ is real, $\|\mathfrak u\|_2^2=\|u_t\|_2^2+\|\nabla u\|_2^2$; moreover $\partial_t\mathfrak u-i|D|\mathfrak u=F$ and $\mathfrak u(0)=0$, hence
\begin{equation}\label{eq:duhamelenergy}
\sqrt{2E_u(t)}=\Big\|\int_0^te^{-it'|D|}F(t')\,dt'\Big\|_2 .
\end{equation}
The total phase is $\Psi=-|k|t-\Theta_\sigma$, and we write $\varphi=\Psi'$; for symmetry we state phase bounds for both signs $\pm|k|$.

\begin{lemma}[Integration by parts in $\ell^2$ form]\label{lem:ibp}
Consider a family of terms $\{(k,p,\sigma)\}$ whose phases satisfy $|\varphi|>0$ and $|\varphi'|\le\Gamma(t)|\varphi|$. Let $I_k(t)=\sum_{p,\sigma}\int_0^te^{i\Psi}A\,dt'$, $B_k(t)=\sum_{p,\sigma}|A|/|\varphi|$ and $X_k(t)=\sum_{p,\sigma}|\partial_tA|/|\varphi|$. Then
\[
\|I(t)\|_{\ell^2_k}\le\|B(0)\|_{\ell^2_k}+\|B(t)\|_{\ell^2_k}+\int_0^t\Gamma\|B\|_{\ell^2_k}+\int_0^t\|X(t')\|_{\ell^2_k}\,dt'.
\]
\end{lemma}
\begin{proof}
Write $e^{i\Psi}=(i\varphi)^{-1}\partial_te^{i\Psi}$ in each term, integrate by parts, sum, and use Minkowski's inequality.
\end{proof}

\subsection{Phase geometry and lattice counting}
\begin{lemma}[Phase geometry]\label{lem:phasegeo}
Let $M>0$, $\Omega_r=(|r|^2+M^2)^{1/2}$, $p,q\in\Z^3$.
\begin{enumerate}
\item[(d)] Difference type, $k=p-q\ne0$, $\varphi=\eps|k|-(\Omega_p-\Omega_q)$, $\eps=\pm1$. Then
\[
|\varphi|\ge\frac{|k|}4\Big(\frac{M^2}{\Omega_p\Omega_q}+\sin^2\theta\Big),
\]
where $\theta$ is the angle between the lines $\R k$ and $\R(p+q)$. If $|p|\ge16\max(|q|,M)$, also $|\varphi|\ge\frac{M^2}{4\Omega_q}+|q|(1-\cos\psi)$, $\psi=\angle(p,q)$.
\item[(s)] Sum type, $k=p+q\ne0$, $\varphi=\eps|k|-(\Omega_p+\Omega_q)$. Then
\[
|\varphi|\ge\frac{M^2}{2\Omega_p}+\frac{M^2}{2\Omega_q}+\frac{|p||q|(1-\cos\psi)}{|p|+|q|}.
\]
\end{enumerate}
If $p+q=0$ in (d) we put $\sin\theta=1$ (then $\Omega_p=\Omega_q$ and $|\varphi|=|k|$); if $p=0$ or $q=0$, the terms containing $\psi$ are $0$.
\end{lemma}
\begin{proof}
(d) If $\eps(\Omega_p-\Omega_q)\le0$, then $|\varphi|\ge|k|$ and the first bound is clear. Otherwise, since $\Omega_p^2-\Omega_q^2=(p+q)\cdot k$,
\[
|\varphi|=|k|-\frac{|(p+q)\cdot k|}{\Omega_p+\Omega_q}=|k|\big(1-\rho|\cos\theta|\big),\qquad\rho=\frac{|p+q|}{\Omega_p+\Omega_q}<1 .
\]
There are two sources of non-resonance. The mass gives
\[
1-\rho\ge\frac{(\Omega_p-|p|)+(\Omega_q-|q|)}{\Omega_p+\Omega_q}\ge\frac{M^2}{2\Omega_p\Omega_q},
\]
because $\Omega_p-|p|\ge M^2/(2\Omega_p)$, and the angle gives $1-|\cos\theta|\ge\frac12\sin^2\theta$. Since $1-\rho|\cos\theta|\ge\frac12[(1-\rho)+(1-|\cos\theta|)]$, the first bound follows.

Let now $|p|\ge16\max(|q|,M)$. If $\eps=-1$, then $|\varphi|\ge|k|\ge\frac{15}{16}|p|$, which is more than the right-hand side. If $\eps=1$,
\[
\varphi=(\Omega_q-|q|)-(\Omega_p-|p|)+\big(|p-q|-|p|+|q|\big)\ge\frac{M^2}{2\Omega_q}-\frac{M^2}{2|p|}+\frac{2|p||q|(1-\cos\psi)}{|p-q|+|p|-|q|},
\]
and the claim follows since $|p|\ge2\Omega_q$ and $|p-q|+|p|-|q|\le2|p|$.

(s) Here $|\varphi|\ge\Omega_p+\Omega_q-|p+q|=(\Omega_p-|p|)+(\Omega_q-|q|)+(|p|+|q|-|p+q|)$, and the last bracket equals $2|p||q|(1-\cos\psi)/(|p|+|q|+|p+q|)$.
\end{proof}

\begin{lemma}[Phase derivatives]\label{lem:phaseexact}
For every term of either type and sign, $|\varphi'|\le4\,(|M'|/M)\,|\varphi|$.
\end{lemma}
\begin{proof}
We use $\Omega_r'=MM'/\Omega_r$. Difference type: $\varphi'=\mp MM'(\Omega_p^{-1}-\Omega_q^{-1})$ and $|\Omega_p-\Omega_q|\le\big||p|-|q|\big|\le|k|$, so $|\varphi'|\le M|M'||k|/(\Omega_p\Omega_q)$, while Lemma~\ref{lem:phasegeo}(d) gives $|\varphi|\ge\frac{|k|}4M^2/(\Omega_p\Omega_q)$. Sum type: $|\varphi'|\le M|M'|(\Omega_p^{-1}+\Omega_q^{-1})$, while Lemma~\ref{lem:phasegeo}(s) gives $|\varphi|\ge\frac{M^2}2(\Omega_p^{-1}+\Omega_q^{-1})$.
\end{proof}
\begin{lemma}[Lattice cones]\label{lem:cone}
For $R\ge1$, a unit vector $e$ and $0<\theta_0\le1$,
\[
\#\{p\in\Z^3:\ R\le|p|<2R,\ \sin\angle(\R p,\R e)\le\theta_0\}\le C(R^3\theta_0^2+R).
\]
\end{lemma}
\begin{proof}
The set lies in a cylinder of length $4R$ and radius $2R\theta_0$; its $1$-neighbourhood has volume $\le CR(R\theta_0+1)^2$.
\end{proof}

\begin{lemma}[Angular bilinear estimate]\label{lem:bilin}
There is an absolute $C_B$ such that for $M\ge1$, every type and sign $\sigma$, and nonnegative $a,b,c\in\ell^2(\Z^3)$,
\[
\sum_{p,q}a_p\,b_q\,c_{k_\sigma(p,q)}\,m_\sigma(p,q)\le C_BM^{-3/2}\|a\|\,\|b\|\,\|c\|,\qquad m_\sigma=\frac1{\Omega_p\Omega_q|\varphi_\sigma|},
\]
the sum running over all pairs with $k_\sigma(p,q)\ne0$.
\end{lemma}
\begin{proof}
\emph{Step 1: reduction to a counting problem.} Split the pairs into
\[
\mathcal A=\{|p|\le16\max(|q|,M)\},\qquad\mathcal B=\{|p|>16\max(|q|,M)\}.
\]
Write $m=m_\sigma$ and omit zero outputs throughout. On finite supports Cauchy--Schwarz gives
\[
 \sum_{\mathcal A}a_pb_qc_km
 \le \Big(\sum_{\mathcal A}b_q^2m^2\Big)^{1/2}
      \Big(\sum_{\mathcal A}a_p^2c_k^2\Big)^{1/2}
 \le \sup_q S_{\mathcal A}(q)^{1/2}\|a\|\|b\|\|c\|,
\]
because $q\mapsto k$ is injective for fixed $p$. On $\mathcal B$ we attach the multiplier to $a$ instead:
\[
\sum_{\mathcal B}a_pb_qc_km\le\Big(\sum_{\mathcal B}a_p^2m^2\Big)^{1/2}\Big(\sum_{\mathcal B}b_q^2c_k^2\Big)^{1/2}\le\sup_pS_{\mathcal B}(p)^{1/2}\|a\|\|b\|\|c\|,
\]
because $p\mapsto k$ is injective for fixed $q$. Exchanging $p$ and $q$ in a difference phase replaces $\eps$ by $-\eps$; since both signs are treated, we may use this symmetry. Finite supports are removed by monotone convergence. It suffices to prove
\begin{equation}\label{eq:schur}
S_{\mathcal A}(q)=\sum_{p:(p,q)\in\mathcal A}\frac1{\Omega_p^2\Omega_q^2\varphi^2}\le CM^{-3},\qquad S_{\mathcal B}(p)=\sum_{q:(p,q)\in\mathcal B}\frac1{\Omega_p^2\Omega_q^2\varphi^2}\le CM^{-3}.
\end{equation}

For $S_{\mathcal A}$ we distinguish (i) $|q|\le M$; (ii) $|q|>M$ and $\frac1{16}|q|\le|p|\le16|q|$; (iii) $|q|>M$ and $|p|<\frac1{16}|q|$. In (iii) either $|q|\ge16M$, which is the situation of $S_{\mathcal B}$ with $p$ and $q$ exchanged, or $M<|q|<16M$, where all frequencies are $\lesssim M$ and $|k|\asymp M$.

\emph{Step 2: summation over cones.} We shall meet the following sum three times. Let $x$ run over the lattice points with $R\le|x|<2R$, let $\vartheta$ be the angle between $x$ and a fixed axis (or between the lines they span), and let $1\le M\le Q$, $R\le CQ$. Then
\begin{equation}\label{eq:conesum}
\sum_{R\le|x|<2R}\frac1{(M^2+Q^2\sin^2\vartheta)^2}\le C\Big(\frac{R^3}{Q^2M^2}+\frac R{M^4}\Big).
\end{equation}
Indeed, a dyadic shell $\sin\vartheta\sim\vartheta_0$ with $\vartheta_0\ge1/R$ contains at most $CR^3\vartheta_0^2$ points by Lemma~\ref{lem:cone}, and
\[
\sum_{\vartheta_0}\frac{R^3\vartheta_0^2}{(M^2+Q^2\vartheta_0^2)^2}\le\frac{CR^3}{Q^2M^2},
\]
as is seen by extending the dyadic sum on either side of $M/Q$: below it sum $R^3\vartheta_0^2/M^4$, and above it sum $R^3/(Q^4\vartheta_0^2)$. The bound remains valid when one range is empty. The thin cone $\sin\vartheta<1/R$ contains at most $CR$ points, each contributing at most $M^{-4}$.

\emph{Step 3: difference type, $k=p-q$.} We use Lemma~\ref{lem:phasegeo}(d).

(i) \emph{Low frequencies: $|q|\le M$, $|p|\le16M$.} Here $\Omega_p,\Omega_q\asymp M$ and $|\varphi|\ge c|k|$. So
\[
\sum_pm^2\le\frac C{M^4}\sum_{0<|k|\le17M}\frac1{|k|^2}\le\frac C{M^3}.
\]

(ii) \emph{Comparable high frequencies: $|q|\sim Q\ge M$, $\frac1{16}|q|\le|p|\le16|q|$.} Now $\Omega_p,\Omega_q\asymp Q$. The angle $\theta$ in Lemma~\ref{lem:phasegeo}(d) is between $k$ and $p+q=2q+k$. We express it by the angle $\theta'$ between $k$ and the fixed vector $q$: when $p+q=0$ the desired inequality holds by convention. Otherwise, as $k\times(2q+k)=2k\times q$ and $|p+q|\le17|q|$,
\[
\sin\theta=\frac{2|k||q|\sin\theta'}{|k||p+q|}\ge\tfrac2{17}\sin\theta'.
\]
Hence $|\varphi|\ge c|k|Q^{-2}(M^2+Q^2\sin^2\theta')$ and
\[
m^2\le\frac C{|k|^2\,(M^2+Q^2\sin^2\theta')^2}.
\]
Sum over $k$ in dyadic shells $|k|\sim R\le CQ$. For $R\le M$ the number of points $CR^3$ gives $CR/M^4$, and these add up to $CM^{-3}$. For $R>M$, \eqref{eq:conesum} gives
\[
\frac C{R^2}\Big(\frac{R^3}{Q^2M^2}+\frac R{M^4}\Big)=C\Big(\frac R{Q^2M^2}+\frac1{RM^4}\Big),
\]
and the sum over $M<R\le CQ$ is $\le C(Q^{-1}M^{-2}+M^{-5})\le CM^{-3}$. Without the gain from the angle, the first term would be $R/M^4$ and the sum would grow like $Q$.

(iii) \emph{Separated frequencies.} Let $|p|\ge16\max(|q|,M)$. By the second bound in Lemma~\ref{lem:phasegeo}(d), $\Omega_q|\varphi|\ge c(M^2+|q|^2(1-\cos\psi))$. For $|q|\le M$ this gives
\[
\sum_{|q|\le M}m^2\le\frac{CM^3}{|p|^2M^4}\le CM^{-3}.
\]
For $Q\le |q|<2Q$, $M\le Q\le |p|/16$, use $1-\cos\psi\ge\frac12\sin^2\psi$ on the entire angular range. By \eqref{eq:conesum} with $R=Q$ the shell costs at most $C|p|^{-2}(QM^{-2}+QM^{-4})$. Summing dyadically from $M$ gives $C|p|^{-1}M^{-2}\le CM^{-3}$. This proves the bound for $S_{\mathcal B}$ and, after exchange, the part $|q|\ge16M$ of (iii) for $S_{\mathcal A}$. In the remaining range $M<|q|<16M$, $\Omega_p,\Omega_q,|k|\asymp M$ and $|\varphi|\ge cM$, so the $O(M^3)$ terms each cost at most $CM^{-6}$.

\emph{Step 4: sum type, $k=p+q$.} We use Lemma~\ref{lem:phasegeo}(s). Now nothing degenerates as $k\to0$, because the lower bound $|\varphi|\ge M^2/(2\Omega_q)$ does not contain $|k|$; the only small denominators are again those of nearly parallel $p,q$. For separated frequencies it gives the same lower bound for $\Omega_q|\varphi|$ as above, and Step 3(iii) applies. For $|q|\le M$, $|p|\le16M$ we have $|\varphi|\ge cM$, and the $CM^3$ terms are $\le CM^{-6}$. For $|q|\sim Q\ge M$ and $|p|\asymp|q|$,
\[
|\varphi|\ge\frac cQ\big(M^2+Q^2(1-\cos\psi)\big),\qquad m^2\le\frac C{Q^2\,(M^2+Q^2(1-\cos\psi))^2}.
\]
There is no factor $|k|$ now, and we sum over $p$ in cones about $q$. Since $1-\cos\psi\ge\frac12\sin^2\psi$, \eqref{eq:conesum} with $R\asymp Q$ bounds the sum by $CQ^{-2}(QM^{-2}+QM^{-4})\le CM^{-3}$.
\end{proof}

\begin{corollary}[Sharpness of the angular estimate]\label{cor:angularsharp}
For each type and sign, let $\mathfrak B_\sigma(M)$ be the supremum of the left-hand side of Lemma~\ref{lem:bilin} over nonnegative triples of unit $\ell^2$ norm. For all $M\ge1$,
\[
 c M^{-3/2}\le\mathfrak B_\sigma(M)\le C M^{-3/2}
\]
with absolute constants.
\end{corollary}
\begin{proof}
Only the lower bound remains. Set $n=\lfloor M\rfloor$, $D=\{0,\ldots,n-1\}^3$,
$A=3ne_1+D$, $B=7ne_1+D$, where $e_1=(1,0,0)$.
Take $K=A+B$ for sums and $K=A-B$ for differences. The first coordinate keeps $0$ out of both sets. We have $|A|=|B|=n^3$ and $|K|=(2n-1)^3$. Use $a=1_A/|A|^{1/2}$, $b=1_B/|B|^{1/2}$ and $c=1_K/|K|^{1/2}$.
For every pair in $A\times B$, $\Omega_p,\Omega_q\lesssim M$ and
$0<|\varphi_\sigma|\le |k|+\Omega_p+\Omega_q\lesssim M$.
The multiplier is therefore at least $c_1 M^{-3}$, uniformly in the signs. The sum is bounded below by
\[
 c_1 M^{-3}\frac{n^6}{n^3(2n-1)^{3/2}}\gtrsim M^{-3/2},
\]
since $M/2\le n\le M$. This tests the positive multiplier. The lower bound for solutions requires the separate constructions of Section~\ref{sec:lower}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:up}(b)}
Let $K\ge\max(1,4D_0)$ be so large that $\frac34K\ge1$ and $|g|(\frac34K)^{\alpha/2}\ge\max(1,m)$. Then $|z-z_0|\le D_0st_1\le|z_0|/4$ on $[0,t_1]$, so $z$ has a fixed sign and $\frac34|z_0|\le|z|\le\frac54|z_0|$. Put $M(t)^2=m^2+g^2|z(t)|^\alpha$. This is a $C^1$ function, $M\ge1$, $M\asymp|z_0|^{\alpha/2}$, and
\begin{equation}\label{eq:Mprime}
\frac{|M'|}M=\frac{\alpha g^2|z|^{\alpha-1}|z'|}{2M^2}\le\frac{|z'|}{|z|}\le\frac{CD_0s}{|z_0|}.
\end{equation}
By \eqref{eq:duhamelenergy} we have to bound $\int_0^te^{-it'|D|}F\,dt'$ in $L^2$. By (P4), $F=\kappa[z]\phi^2+O_{L^2}(1)$, and the error contributes $Ct_1$. The Fourier mode $k=0$ of the main term contributes at most
\[
C\int_0^{t_1}|z|^{\alpha-1}\mu^2\,dt\le C\int_0^{t_1}|z|^{-1}\,dt\le Ct_1
\]
by (P2). For $k\ne0$ we insert \eqref{eq:expansion} with $\lambda=\kappa[z]$ and apply Lemma~\ref{lem:ibp}; by Lemma~\ref{lem:phaseexact} and \eqref{eq:Mprime} we may take $\Gamma=4|z'|/|z|$. (For smooth data the $w_k$ decay rapidly, so all sums converge.)

\emph{The basic bound.} Put $a_p=\Omega_p|w_p|$. By Lemma~\ref{lem:modulated}, (P1) and (P2),
\[
\|a\|_{\ell^2}\le C(\|\nabla\phi\|_2+\|\phi_t\|_2+M\mu)\le C,\qquad\text{since }M\mu\le m\mu+|g||z|^{\alpha/2}\mu\le C .
\]
More generally, let $b_q=\Omega_q|w^\sharp_q|$ for another sequence $w^\sharp$. By duality and Lemma~\ref{lem:bilin},
\begin{equation}\label{eq:basicbil}
\begin{aligned}
\Big\|\sum_p\frac{|\lambda|\,|w_p|\,|w^\sharp_q|}{|\varphi|}\Big\|_{\ell^2_{k\ne0}}
&=|\lambda|\sup_{\|c\|=1}\sum_{p,q:\,k\ne0}\frac{a_p b_q|c_k|}{\Omega_p\Omega_q|\varphi|}\\
&\le C|\lambda|M^{-3/2}\|a\|\|b\|\le C|z_0|^{-(4-\alpha)/4}\|b\|,
\end{aligned}
\end{equation}
where $q=\pm(k-p)$ and the last step is $\alpha-1-\frac{3\alpha}4=-\frac{4-\alpha}4$.

\emph{Boundary terms.} With $w^\sharp=w$, \eqref{eq:basicbil} gives $\|B(t)\|\le C|z_0|^{-(4-\alpha)/4}$ for all $t\le t_1$.

\emph{The change of the phases.} By \eqref{eq:Mprime} and the assumption $|z_0|\ge Kst_1$,
\[
\int_0^{t_1}\Gamma\,dt\le\frac{Cst_1}{|z_0|}\le C,\qquad\text{so}\qquad\int_0^{t_1}\Gamma\|B\|\,dt\le C|z_0|^{-(4-\alpha)/4}.
\]
Apart from the constant sign of $z$, this is the only place where $|z_0|\ge Kst_1$ is needed.

\emph{The change of the amplitudes.} Up to sign reversals of the input indices,
\[
 |\partial_t A|\le C|\lambda'||w_p||w_q|
 +C|\lambda|\big(|w'_p||w_q|+|w_p||w'_q|\big).
\]
Since $|\lambda'|\le C|\lambda||z'|/|z|$, the first contribution is bounded as for $\Gamma\|B\|$. For the other two apply \eqref{eq:basicbil} with $w^\sharp=w'$ in either input, using the invariance of the weighted norms under reflection. By Lemma~\ref{lem:modulated} and (P7),
\[
\|\Omega w'\|_{\ell^2}\le\|G\|_2+\frac{|M'|}M\|\phi_t\|_2\le C\big(1+|z_0|^{(4-\alpha)/4}\big)+C\Gamma .
\]
The last term is again harmless, and the first contributes
\[
C\int_0^{t_1}|z_0|^{-(4-\alpha)/4}\big(1+|z_0|^{(4-\alpha)/4}\big)\,dt\le Ct_1 .
\]
Here the growth of the error $G$ in (P7) is compensated exactly by the gain from the integration by parts. Altogether $\sqrt{2E_u(t)}\le C(|z_0|^{-(4-\alpha)/4}+t_1)$ for $t\le t_1$. \qed

\begin{remark}[The term $t_1^2$]\label{rem:angular}
The term $t_1^2$ arises from the bounds on $\Wc$, $R_1$, $R_2$ and the zero output of $u$. We do not know whether it is attained. For the model potential a resonance $s|q|\approx2\Omega$ between $\Wc$ and $\phi^2$ is a possible mechanism.
\end{remark}

\section{Lower bounds}\label{sec:lower}
In this section $(\mathrm H_\alpha)$ holds with $\frac43<\alpha\le2$, except that Proposition~\ref{prop:short} and its proof hold for all $1<\alpha\le2$.

\subsection{Short times}
\begin{proposition}\label{prop:short}
For every $C_1>0$ there are $c,s_1>0$ with $E_s(t;0)\ge ct^2$ for $0<t\le C_1/s$ and $s\ge s_1$.
\end{proposition}
\begin{proof}
On the time scale $s^{-1}$ the leading evolution is that of $v$. We take $\phi_0=A$ with a small constant $A$, $\phi_1=u_0=u_1=0$, and $v_0$, $v_1/s$ smooth and independent of $s$. Write $t=\sigma/s$, $\sigma\le C_1$. Then $\phi=A+O_{H^1}(s^{-1})$, $u=O_{H^1}(s^{-1})$ and $v(\sigma/s)=\mathsf V(\sigma)+O_{H^1}(s^{-1})$, where
\[
\mathsf V_{\sigma\sigma}-\Delta\mathsf V=-P_W(A,\mathsf V),\qquad(\mathsf V,\mathsf V_\sigma)(0)=(v_0,v_1/s).
\]
To justify these estimates take $s\ge\max(1,C_1)$. The $H^1$ norm of $v$ stays bounded because $\|v-v_0\|_2\le B_E\sigma$. The energy and the fixed initial data likewise bound $u,\phi$ in $H^1$. Thus the slow equations, written as wave equations, have bounded $L^2$ forcing. Their homogeneous solutions here are constant, giving
$\|\phi-A\|_{H^1}+\|u\|_{H^1}\le C\sigma/s$.
For fixed $A$, \eqref{eq:H3} makes $P_W(A,\cdot)$ globally Lipschitz, so $\mathsf V$ stays bounded in $H^1$ on this interval. Write $D(\sigma)=v(\sigma/s)-\mathsf V(\sigma)$. Its data vanish. By the local Lipschitz estimate in Lemma~\ref{lem:gwp} the inhomogeneous wave estimate gives
\[
 \|D(\sigma)\|_{H^1}+\|D_\sigma(\sigma)\|_2
 \le C_{C_1}\int_0^\sigma(\|D(\xi)\|_{H^1}+\xi/s)\,d\xi .
\]
Gronwall gives the claimed comparison and an $O(s^{-1})$ source error in $L^2$. Also $\|P_W(A,\mathsf V)\|_{H^1}\le C$ by \eqref{eq:H3}. Using $\|(\cos(h|D|)-1)f\|_2\le |h|\|\nabla f\|_2$ in Duhamel's formula gives
\begin{equation}\label{eq:shortI}
u_t(\sigma/s)=\frac1s\,I(\sigma)+O_{L^2}(\sigma s^{-2}),\qquad I(\sigma)=\int_0^\sigma P_W(A,\mathsf V(\tau))\,d\tau ,
\end{equation}
and we need data with $\|I(\sigma)\|_2\ge c\sigma$. For small $\sigma$ this is easy. For $\sigma$ of order one the difficulty is that $\mathsf V$ oscillates and $I(\sigma)$ may vanish for a given solution. We avoid this by comparing two solutions.

\emph{Small $\sigma$.} Let $v_1=0$ and let $v_0$ have mean zero and equal a large constant $N$ on a small ball. For example, take a smooth bump $\chi_\varrho$ equal to one on the ball and supported on twice the ball, and set $v_0=N(\chi_\varrho-\bar\chi_\varrho)/(1-\bar\chi_\varrho)$. Its gradient costs $O(N^2\varrho)$ in energy. Choose $N$ first, then $\varrho$ small, then $0<A\le1$ small. The remaining initial energy tends to zero with $A$ since $P(0,w)=0$ by \eqref{eq:H1}. By \eqref{eq:H1}, $P_W(A,N)\ge A^2(\kappa N^{\alpha-1}-2C_0)>0$, so $\|I(\sigma)\|_2\ge c\sigma$ for $\sigma\le\delta$ with some $\delta>0$. We fix such data and $\delta$; in the second range $N$, $A$ and the ball are chosen anew.

\emph{The range $\delta\le\sigma\le C_1$.} Take $v_0=0$ and two choices of $v_1$: first $v_1=0$, then $v_1/s=X_1:=N\varrho^{-1}\chi((x-x_0)/\varrho)$ with a radial $0\le\chi\in C_c^\infty(B_1)$, $\chi\not\equiv0$. Let $I^0,I^1$ be the corresponding functions; we show that
\begin{equation}\label{eq:twodata}
\|(I^1-I^0)(\sigma)\|_2\ge c_1>0\qquad\text{for all }\sigma\in[\delta,C_1].
\end{equation}
Then $\max_j\|I^j(\sigma)\|_2\ge c_1/2$, and by \eqref{eq:shortI} one of the two solutions has $E_u(\sigma/s)\ge cs^{-2}\ge c't^2$.

Put $\Pi_A(w)=A^{-2}P_W(A,w)$. By \eqref{eq:H1} and \eqref{eq:H3} these functions are Lipschitz uniformly in $A\le1$, and $|\Pi_A(w)-\kappa[w]|\le C$. For each solution the fast forcing is $-A^2\Pi_A(\mathsf V)$, of $L^2$ norm at most $CA^2(1+\|\mathsf V\|_2)$. The wave estimate and Gronwall first bound $\|\mathsf V\|_{H^1}$ uniformly in $0<A\le1$ and then give an $O_{C_1,N,\varrho}(A^2)$ difference in $H^1$ from the corresponding free solution. These free solutions are zero and $X^f$, with the latter having data $(0,X_1)$. Consequently
\[
A^{-2}(I^1-I^0)(\sigma)=\int_0^\sigma\big(\Pi_A(X^f)-\Pi_A(0)\big)\,d\tau+O_{L^2}\big(C(N,\varrho)A^2\big).
\]
Lift $X_1$ periodically. Kirchhoff's formula gives
\[
 X^f(\tau,x)=\frac{\tau}{4\pi}\int_{\mathbb S^2}X_1(x+\tau e)\,dS(e)\ge0 .
\]
Choose a closed radial subinterval of $(0,1)$ of positive length on which $\chi$ is strictly positive. For $|x-x_0|\le c\varrho$, shrinking the subinterval and taking $c$ small gives a time interval of length $\gtrsim\varrho$ on which $X^f\gtrsim N$. The central copy contributes only up to $2\varrho$. During this time $\Pi_A(X^f)-\Pi_A(0)\ge\kappa(X^f)^{\alpha-1}-C$. Each of the $O_{C_1}(1)$ other copies can contribute only for a time $O(\varrho)$ at distance bounded below. Its angular cap has area $O(\varrho^2/\tau^2)$, hence its wave has size $O(N\varrho)$. Uniform Lipschitz continuity bounds the total error from these copies even when their arrival times overlap. For $\sigma\ge\delta\ge2\varrho$ we obtain
\[
\int_0^\sigma\big(\Pi_A(X^f)-\Pi_A(0)\big)\,d\tau\ge cN^{\alpha-1}\varrho-C\varrho-C(C_1)N\varrho^2 .
\]
Choose $N$ large and then $\varrho$ small so that the right side is at least $c' N^{\alpha-1}\varrho$ and $\|X_1\|_2^2=O(N^2\varrho)$ leaves energy slack. Taking the $L^2$ norm over this ball gives a lower bound $c''N^{\alpha-1}\varrho^{5/2}$. With these parameters fixed, choose $A>0$ small enough to meet both budgets and absorb the $O_{L^2}(A^2)$ error in the rescaled difference. Multiplying back by $A^2$ proves \eqref{eq:twodata}.
\end{proof}

\subsection{Concentrated control fields: two zero-mode mechanisms}
Take a real nonzero $f\in C_c^\infty(B_1)$ and $h\in C_c^\infty(B_2)$ with $0\le h\le1$ and $h\equiv1$ on $B_1$; for $x_0\in\T^3$ and small $r$ let $\psi_r=h((x-x_0)/r)$ and $\Psi_r(\ell)=\cos(\ell|D|)\psi_r$. On the torus,
\begin{equation}\label{eq:testfn}
\begin{gathered}\|\Psi_r(\ell)\|_2\le r^{3/2}\|h\|_2,\qquad\|\Psi_r(\ell)-\psi_r\|_2\le\tfrac12\ell^2r^{-1/2}\|\Delta h\|_2,\\\|\Psi_r(\ell)\|_3\le C\|\psi_r\|_2^{1/2}\|\psi_r\|_{H^1}^{1/2}\le Cr.\end{gathered}
\end{equation}
By Duhamel's formula and $u(0)=u_t(0)=0$,
\begin{equation}\label{eq:duhamel}
\langle u_t(t),\psi_r\rangle=\int_0^t\langle F(q),\Psi_r(t-q)\rangle\,dq,\qquad 2E_u(t)\ge\frac{|\langle u_t(t),\psi_r\rangle|^2}{\|\psi_r\|_2^2}\ge cr^{-3}|\langle u_t(t),\psi_r\rangle|^2.
\end{equation}
Take the data
\begin{equation}\label{eq:concdata}
u_0=u_1=0,\qquad v_0\equiv a\,r^{-2/\alpha},\qquad v_1\equiv\beta s,\qquad\phi_0=r^{-1/2}f\big((x-x_0)/r\big),\qquad\phi_1=0,
\end{equation}
with $a,\beta\ge0$. Then $\vb_0=ar^{-2/\alpha}$, $\mu(0)=r\|f\|$, and
\[
H=\tfrac12V\beta^2+\tfrac12\|\nabla f\|^2+\tfrac12g^2a^\alpha\|f\|^2+O(r^{\gamma/\alpha}).
\]
(The error comes from the lower-order part of $P$, the largest term being $\int|\phi_0|^3|v_0|=O(r^{3/2-2/\alpha})$, and $\frac32-\frac2\alpha=\frac\gamma\alpha>0$.) So we can choose $f,a,\beta$ first and then $r_0$ such that for $r\le r_0$ the data lie in $D_s(ar^{-2/\alpha})$.

\emph{The test.} Let $t\le r$. We insert $F=\kappa[z]\phi^2+(F-\kappa[z]\phi^2)$ in \eqref{eq:duhamel} and compare $\phi(q)$ with $\phi_0$ and $\Psi_r(t-q)$ with $\psi_r$. The main term is
\[
T_1=\kappa[z(q)]\langle\phi_0^2,\psi_r\rangle=\kappa[z(q)]\,r^2\|f\|^2 .
\]
The errors are, for $q\le t$,
\begin{align*}
|T_2|&=|\kappa[z]\langle\phi_0^2,\Psi_r(t-q)-\psi_r\rangle|\le C|z|^{\alpha-1}\,r^{1/2}\cdot t^2r^{-1/2}=C|z|^{\alpha-1}t^2,\\
|T_3|&=|\kappa[z]\langle\phi^2-\phi_0^2,\Psi_r(t-q)\rangle|\le C|z|^{\alpha-1}\|\phi(q)-\phi_0\|_2\|\phi+\phi_0\|_6\|\Psi_r\|_3\le C|z|^{\alpha-1}\,t\,r,\\
|T_4|&=|\langle F-\kappa[z]\phi^2,\Psi_r(t-q)\rangle|\le C\|\Psi_r\|_2\le Cr^{3/2},
\end{align*}
by \eqref{eq:testfn}, $\|\phi_t\|_2\le B_E$ and (P4). Thus $T_2$ and $T_3$ are smaller than $T_1$ by the factors $(t/r)^2$ and $t/r$, and $T_4$ is small if $|z|^{\alpha-1}r^{1/2}$ is large. What remains is to control $z$ itself. This is the reaction of the control field on the zero mode, and it is what limits the construction. Since $\mu(q)\le\mu(0)+B_Eq\le Cr$, (P6) gives
\begin{equation}\label{eq:reaction}
|z''|\le Cs^2\big(|z|^{\alpha-1}r^2+r^{3/2}\big)\qquad\text{on }[0,t].
\end{equation}

\begin{proposition}[Velocity excitation]\label{prop:st3}
There are $C_1,c_*,c,s_1>0$ with $E_s(t;0)\ge cs^\gamma t^{2+\gamma}$ for $C_1/s\le t\le c_*s^{-\omega}$ and $s\ge s_1$.
\end{proposition}
\begin{proof}
Take $a=0$, $\beta>0$ in \eqref{eq:concdata}, so that the zero mode starts as $z\approx\beta sq$, and let $r=\theta(st)^{-\alpha/2}$ with a small $\theta\in(0,1]$. This choice comes from a balance. By \eqref{eq:reaction} the reaction changes $z\approx\beta st$ by the relative amount $s^2t^2(st)^{\alpha-2}r^2=(st)^\alpha r^2$, which is at most $\theta^2$ exactly for $r\le\theta(st)^{-\alpha/2}$; the gain, computed below, is proportional to $r$, so we take the largest such $r$. We assume $t\le r$, as needed for \eqref{eq:reaction}; this follows from the condition $t\le\eta r$ below. With $|z(q)|\le D_0sq\le D_0st$, integrating \eqref{eq:reaction} twice,
\begin{equation}\label{eq:zexp}
|z(q)-\beta sq|\le Cs^2q^2\big((st)^{\alpha-1}r^2+r^{3/2}\big)=Cs^2q^2\Big(\frac{\theta^2}{st}+\frac{\theta^{3/2}}{(st)^{3\alpha/4}}\Big)\le Csq\big(\theta^2+\theta^{3/2}(st)^{-\gamma/2}\big),
\end{equation}
where we used $q\le t$ and $1-\frac{3\alpha}4=-\frac\gamma2$. For $\theta$ small and $st\ge1$ the right side is at most $\frac12\beta sq$. Hence $z\ge\frac12\beta sq$ and
\[
\int_0^tT_1\,dq\ge cs^{\alpha-1}t^\alpha r^2 .
\]
Relative to this, the integrals of $T_2$ and $T_3$ are $O((t/r)^2)$ and $O(t/r)$, and that of $T_4$ is $O(r^{-1/2}(st)^{1-\alpha})=O(\theta^{-1/2}(st)^{-\gamma/2})$. We choose $\theta$, then $\eta$ such that $t\le\eta r$ makes the first two small, and then $C_1$ such that $st\ge C_1$ makes the third small and gives $r\le r_0$. The condition $t\le\eta r$ reads $s^{\alpha/2}t^{(\alpha+2)/2}\le\eta\theta$, that is, $t\le c_*s^{-\omega}$; this is where the critical time comes from. By \eqref{eq:duhamel},
\[
E_u(t)\ge cr^{-3}\big(s^{\alpha-1}t^\alpha r^2\big)^2=cs^{2\alpha-2}t^{2\alpha}r=c\,\theta\,s^\gamma t^{2+\gamma}.\qedhere
\]
\end{proof}

\begin{proposition}[Initial zero mode]\label{prop:Z}
Take $\beta=0$, $a>0$. There are $\tau_0,\theta_0\in(0,1]$ and $r_0,c>0$ such that for $0<r\le r_0$, $0<t\le\tau_0r$ and $st\,r^{2/\alpha}\le\theta_0$,
\[
E_u(t)\ge c\,t^2r^{-2\gamma/\alpha}=c'\,\vb_0^{\,\gamma}\,t^2 .
\]
\end{proposition}
\begin{proof}
Now $z(0)=ar^{-2/\alpha}$, $z'(0)=0$. As long as $|z|\le2ar^{-2/\alpha}$, integrating \eqref{eq:reaction} twice gives
\[
|z(q)-ar^{-2/\alpha}|\le Cs^2t^2\big(r^{-2(\alpha-1)/\alpha}r^2+r^{3/2}\big)=Cr^{-2/\alpha}(st\,r^{2/\alpha})^2\big(1+r^{\gamma/\alpha}\big),
\]
so for $\theta_0$ small $z$ stays in $[\frac12,2]ar^{-2/\alpha}$ on $[0,t]$. Then $\int_0^tT_1\ge cr^{-2(\alpha-1)/\alpha}r^2t$, and the errors from $T_2,T_3,T_4$ are smaller by the factors $(t/r)^2$, $t/r$ and $r^{-1/2+2(\alpha-1)/\alpha}=r^{\gamma/\alpha}$. For $\tau_0,r_0$ small, \eqref{eq:duhamel} gives $E_u\ge ct^2r^{-3}(r^{2/\alpha})^2=ct^2r^{-2\gamma/\alpha}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:phase} and of Theorem~\ref{thm:up}(c)}\label{ssec:sharp}
\emph{Lower bound in Theorem~\ref{thm:phase}(a).} Take $C_1$ and $c_*$ from Proposition~\ref{prop:st3} and use Proposition~\ref{prop:short} with this $C_1$. Decrease $c_*$ and increase $s_0$ so that $c_*\le1$ and $c_*s_0^{-\omega}\le\tau_0r_0$. Since $D_s(0)\subset D_s(Z)$, $E_s(t;Z)$ is nondecreasing in $Z$. For $st\le C_1$ the sum $t^2+s^\gamma t^{2+\gamma}$ is $\asymp t^2$, and for $st\ge C_1$ it is $\asymp s^\gamma t^{2+\gamma}$ (we may assume $C_1\ge1$); so the first two terms of $\Lambda$ are covered. The third term is $\le Ct^2$ if $Z\le Z_1:=ar_0^{-2/\alpha}$. Let $Z\ge Z_1$ and put $r=\max\{(a/Z)^{\alpha/2},t/\tau_0\}$. Then $r\le r_0$, $t\le\tau_0r$, $\vb_0=ar^{-2/\alpha}\le Z$ and $\vb_0\asymp\min(Z,t^{-2/\alpha})$. If $r=t/\tau_0$, then $st\,r^{2/\alpha}\le C(s^\omega t)^{1/\omega}\le Cc_*^{1/\omega}\le\theta_0$ for $c_*$ small, and Proposition~\ref{prop:Z} applies. If $r=(a/Z)^{\alpha/2}$, the condition $st\,r^{2/\alpha}\le\theta_0$ reads $Z\ge ast/\theta_0$, and then Proposition~\ref{prop:Z} applies; when it fails, $t^2Z^\gamma\le Ct^2(st)^\gamma$ is covered by the first two terms.
For $Z=\infty$ interpret $a/Z=0$. The three terms may be attained by different data, since the maximum of three terms is at least a third of their sum.

\emph{Upper bound.} Let $L\ge1$, $t\le\min(1,Ls^{-\omega})$, so that $st\le L^{1/\omega}t^{-2/\alpha}$, and let $K_L=K\max(1,L^{1/\omega})$ with $K$ from Theorem~\ref{thm:up}(b). If $|\vb_0|\le K_Lt^{-2/\alpha}$, Theorem~\ref{thm:up}(a) gives $E_u(t)\le C_L\Lambda(t,Z)$. If $|\vb_0|\ge K_Lt^{-2/\alpha}$, Theorem~\ref{thm:up}(b) with $t_1=t$ gives
\[
E_u(t)\le C(t^{(4-\alpha)/\alpha}+t^2)\le Ct^{(4-\alpha)/\alpha}=Ct^2(t^{-2/\alpha})^\gamma\le C\Lambda(t,Z),
\]
because $(4-\alpha)/\alpha\le2$ and $Z\ge|\vb_0|\ge t^{-2/\alpha}$. With $L=1$ this proves (a).

\emph{(b).} First suppose $L\ge1$. Let $s_L\ge s_0$ with $Ls_L^{-\omega}\le1$. For $t\le Ls^{-\omega}$ we have $s^\gamma t^{2+\gamma}\le C_Ls^{\gamma-(2+\gamma)\omega}=C_Ls^{-\varsigma}$, $t^{(4-\alpha)/\alpha}\le C_Ls^{-\varsigma}$ and $t^2\le C_Ls^{-2\omega}\le C_Ls^{-\varsigma}$, since $2\alpha\ge4-\alpha$. This is the upper bound. For the lower bound take $t=c_*s^{-\omega}\le Ls^{-\omega}$ in (a).
For $0<L<1$ use the upper bound for $L=1$, and (a) at $t=\min(c_*,L)s^{-\omega}$ for the lower bound.

\emph{Theorem~\ref{thm:up}(c).} The upper bound is (b) with $t_1\le Z/(Ks)$ and $t_1^2\le Z^{-(4-\alpha)/2}$. For the lower bound use the data \eqref{eq:concdata} with $\beta=0$ and $r=(a/Z)^{\alpha/2}$, so that $\vb_0=Z$, at the time $t=\tau_0r\le t_1$. The hypotheses of Proposition~\ref{prop:Z} hold if $r\le r_0$ and $s\tau_0(a/Z)^{(\alpha+2)/2}\le\theta_0$, i.e.\ if $Z\ge C_2s^{2/(\alpha+2)}$ with $C_2$ large. This gives $E_u\ge cZ^\gamma\tau_0^2r^2=c'Z^{\gamma-\alpha}=c'Z^{-(4-\alpha)/2}$. The range of $t_1$ is nonempty for $C_2$ large, because $\alpha>\frac43$ gives $\frac\alpha2>\frac{4-\alpha}4$. \qed

The supremum in Theorem~\ref{thm:phase} allows the data to change with the observation time. On the critical time band a single family of data attains the sharp order simultaneously:
\begin{corollary}[Simultaneous lower bound on the critical time band]\label{cor:band}
There exist $b_*\in(0,1]$ and a family $d_s\in D_s(0)$ depending only on $s$ (the data \eqref{eq:concdata} with $a=0$, $\beta>0$ and $r=s^{-\omega}$), such that for every $0<a'<b'\le b_*$ there are $c,C,s_{a'}>0$ with
\[
cs^{-\varsigma}\le E_u(\tau s^{-\omega};d_s)\le Cs^{-\varsigma},\qquad a'\le\tau\le b',\ s\ge s_{a'}.
\]
\end{corollary}
\begin{proof}
With $t=\tau s^{-\omega}$ we have $t/r=\tau$ and $r=\tau^{\alpha/2}(st)^{-\alpha/2}$, so the proof of Proposition~\ref{prop:st3} applies with $\theta=\tau^{\alpha/2}$. Its errors are $O(\tau^\alpha)$, $O(\tau)$ and terms that tend to $0$ as $s\to\infty$ for $\tau\ge a'$. Take $b_*$ small and then $s$ large. The upper bound is Theorem~\ref{thm:up}(a) with $\vb_0=0$.
\end{proof}

\begin{remark}\label{rem:mechanism}
The zero mode is essential: for the model potential and $a=\beta=0$ in \eqref{eq:concdata} the fields $u$ and $v$ vanish identically.
\end{remark}

\begin{remark}[Several control fields; sketch]\label{rem:vector}
Let $\phi=(\phi_1,\dots,\phi_n)$ and let the leading part of $P$ be $\frac12|W|^\alpha\sum_ig_i^2\phi_i^2$ with all $g_i\ne0$, with $P\ge0$ and the other bounds of $(\mathrm H_\alpha)$ unchanged. The proofs of Theorems~\ref{thm:up} and~\ref{thm:phase} go through component by component, since the main source $\frac\alpha2[z]\sum_ig_i^2\phi_i^2$ contains no mixed products. This needs that $\phi$ and $u$ have the same propagation speed; different speeds change the phase geometry.
\end{remark}

\subsection{A numerical illustration}\label{ssec:num}
We solved the full system \eqref{eq:system} for radial fields on a ball of volume $V$ with Neumann conditions ($m=0$, $g=1$; leapfrog in time, graded finite volumes, relative energy drift below $2\times10^{-9}$). The data are \eqref{eq:concdata} with $a=0$, $\beta=1$, $f(y)=(1-|y|^2)^3$ on $|y|<1$, and $r=s^{-\omega}$. The table shows $10^3\,s^{\varsigma}\max_{t\le2r}E_u(t)$ and, in the last column, the local exponent between $s=10^4$ and $10^5$.
\begin{center}
\begin{tabular}{lcccccc}
\hline
$P$ & $-\varsigma$ & $s=10^2$ & $10^3$ & $10^4$ & $10^5$ & local exponent\\\hline
$\frac12\phi^2W^2$ & $-0.5000$ & $1.44$ & $1.44$ & $1.44$ & $1.44$ & $-0.5000$\\
$\frac12\phi^2(1+W)^2+\frac14\phi^4$ & $-0.5000$ & $1.69$ & $1.51$ & $1.46$ & $1.45$ & $-0.5046$\\
$\frac12\phi^2(1+W^2)^{0.9}$ & $-0.5789$ & $1.14$ & $1.14$ & $1.14$ & $1.14$ & $-0.5791$\\
$\frac12\phi^2(1+W^2)^{0.8}$ & $-0.6667$ & $0.90$ & $0.89$ & $0.89$ & $0.89$ & $-0.6667$\\\hline
\end{tabular}
\end{center}
The first two rows are consistent with a common leading value. The experiment uses a ball, whereas \eqref{eq:comp} concerns expanding tori. The comparison is qualitative. The mesh is proportional to $r$; the entries are accurate to about $1\%$, and the local exponents were computed from unrounded values. No numerical result is used in the proofs.

\section{Necessary conditions for the sharp order}\label{sec:necessary}
In this section $(\mathrm H_2)$ holds, so $\alpha=2$, $\gamma=1$ and $F=g^2z\phi^2+O_{L^2}(1)$ by (P4). The letters $a,b$ denote local constants. Fix $Z_0\ge0$ and $L\ge1$, and consider families $d_s\in D_s(Z_0s^{1/2})$ and the window $T_s=Ls^{-1/2}\le1$. By (P3), on the window
\[
|z|\le Z_0\sqrt s+D_0L\sqrt s=:B_z\sqrt s.
\]
Constants in this section may depend on $Z_0$.

The restriction $|\vb_0|\le Z_0s^{1/2}$ is no loss. If $\sup_{t\le T_s}E_u\ge c_0s^{-1/2}$ and $|\vb_0|\ge KLs^{1/2}$, Theorem~\ref{thm:up}(b) with $t_1=T_s$ gives $c_0s^{-1/2}\le C(|\vb_0|^{-1}+L^2s^{-1})$, hence $|\vb_0|\le(2C/c_0)s^{1/2}$ for $s$ large.

\subsection{Additional integrability}
\begin{proposition}\label{prop:Lp}
Fix $6<p\le\infty$ and let $K_{p,s}=\max\{1,\operatorname{ess\,sup}_{0<q<T_s}\|\phi(q)\|_p\}$. If $K_{p,s}<\infty$, then for $s$ large,
\[
\sup_{0\le t\le T_s}E_u(t)\le C_{p,L}K_{p,s}^{2p/(p-2)}s^{-(p-4)/(p-2)}\quad(p<\infty),\qquad\sup_{0\le t\le T_s}E_u(t)\le C_{\infty,L}K_{\infty,s}^2s^{-1}.
\]
\end{proposition}
\begin{proof}
Let $a=\frac{p-4}{p-2}$, $b=2-a$ and $\gamma_p=1-a=\frac2{p-2}$. Interpolation gives $\|\phi\|_4^2\le\mu^a\|\phi\|_p^b$, and $|z|\mu^a=|z|^{\gamma_p}(|z|\mu)^a\le C|z|^{\gamma_p}\le Cs^{\gamma_p/2}$, so $\|F\|_2\le CK_{p,s}^bs^{\gamma_p/2}$; now integrate over $t\le Ls^{-1/2}$ and note $\gamma_p-1=-a$. For $p=\infty$ use $\|\phi\|_4^2\le\mu\|\phi\|_\infty$.
\end{proof}

\begin{corollary}\label{cor:Lp}
If $\sup_{t\le T_s}E_u(t;d_s)\ge c_0s^{-1/2}$, then $K_{p,s}\ge cs^{1/4-3/(2p)}$ for $6<p<\infty$, and $K_{\infty,s}\ge cs^{1/4}$. In particular, uniform $L^p$ bounds ($p>6$) on the window rule out the sharp order.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:Lp}, $K^{2p/(p-2)}\ge cs^{a-1/2}$, and $(a-\frac12)\frac{p-2}{2p}=\frac{p-6}{4p}$.
\end{proof}
The data of Propositions~\ref{prop:st3} and~\ref{prop:Z} with $r\asymp s^{-1/2}$ have $\|\phi_0\|_p\asymp s^{1/4-3/(2p)}$, which matches this power at time $0$.

\subsection{The endpoint: amplitude truncation and concentration in time}
Let $e_s(q,R)=\int_{\{|\phi(q)|>R\}}|\phi(q,x)|^6dx$ and $\mathcal D_s(R)=T_s^{-1}\int_0^{T_s}e_s(q,R)\,dq$.
\begin{proposition}\label{prop:trunc}
There is $C_L$ such that for $R\ge1$ and $s$ large,
\[
\sqrt s\sup_{t\le T_s}E_u(t)\le C_L\Big(\frac{(1+R)^2}{\sqrt s}+\mathcal D_s(R)^{1/2}\Big).
\]
\end{proposition}
\begin{proof}
Split $\phi^2$ according to $|\phi|\le R$ and $|\phi|>R$: $\|\phi^21_{\le R}\|_2\le R\mu$, and, since $\mu=\|\phi\|_2$, the Cauchy--Schwarz inequality for $\phi^4=|\phi|\cdot|\phi|^3$ gives $\|\phi^21_{>R}\|_2\le\mu^{1/2}e_s(q,R)^{1/4}$. Using $|z|\mu\le C$ and $|z|\mu^{1/2}\le C|z|^{1/2}\le CB_z^{1/2}s^{1/4}$, we get $\|F\|_2\le C[1+R+s^{1/4}e_s(q,R)^{1/4}]$. For $t\le T_s$, Jensen's inequality gives $\sqrt{2E_u(t)}\le C(1+R)T_s+Cs^{1/4}T_s\mathcal D_s(R)^{1/4}$. Since $T_s=Ls^{-1/2}$, squaring gives the claim.
\end{proof}

\begin{corollary}\label{cor:UI}
If $\lim_{R\to\infty}\limsup_{s\to\infty}\mathcal D_s(R)=0$, then $\sup_{t\le T_s}E_u=o(s^{-1/2})$.
\end{corollary}

\begin{proposition}[Joint necessary conditions]\label{prop:joint}
Assume $\sup_{t\le T_s}E_u(t;d_s)\ge c_0s^{-1/2}$. There are positive constants $a,b,B_\mu,\varkappa,\eta,c_I,\rho$, depending only on the fixed budgets, $Z_0$, $L$ and $c_0$, such that for $s$ large there is a measurable set $G_s\subset(0,T_s)$ with $|G_s|\ge\rho T_s$ on which, for almost every $q$, simultaneously
\[
\begin{gathered}
a\sqrt s\le|z(q)|\le B_z\sqrt s,\qquad bs^{-1/2}\le\mu(q)\le B_\mu s^{-1/2},\qquad\\
\int_{\{|\phi(q)|>\varkappa s^{1/4}\}}|\phi|^6\ge\eta,\qquad\frac{g^2}2\|\phi W\|_2^2\ge c_I,
\end{gathered}
\]
and the high-amplitude set $\{|\phi(q)|>\varkappa s^{1/4}\}$ has measure at most $Cs^{-3/2}$.
\end{proposition}
\begin{proof}
On the window $\|F\|_2$ is bounded by each of
\[
C(1+|z|^{1/2}),\qquad C(1+|z|\mu^{1/2}),\qquad C\big(1+R+|z|^{1/2}e_s(q,R)^{1/4}\big),
\]
by (P4) and the proof of Proposition~\ref{prop:trunc}; in particular $\|F\|_2\le C_Ls^{1/4}$. For $\sqrt s\,E_u$ to be of order one, $s^{-1/4}\|F\|_2$ must be of order one on a fixed proportion of the window, and then none of the three bounds may be small. To quantify this let $R_s=\varkappa s^{1/4}$ and
\[
G_s=\{q:\ |z|\ge a\sqrt s,\ \mu\ge bs^{-1/2},\ e_s(q,R_s)\ge\eta\}.
\]
Off $G_s$ one of the conditions fails, and accordingly $\|F\|_2$ is at most $C(1+\sqrt a\,s^{1/4})$, $C(1+B_z\sqrt b\,s^{1/4})$ or $C[1+(\varkappa+B_z^{1/2}\eta^{1/4})s^{1/4}]$. By (P5) and the assumption,
\[
\sqrt{2c_0}\le s^{1/4}\int_0^{T_s}\|F\|_2\le C_1\Big(s^{-1/4}+\sqrt a+\sqrt b+\varkappa+\eta^{1/4}+\frac{|G_s|}{T_s}\Big).
\]
Choosing $a,b,\varkappa,\eta$ small and then $s$ large we get $|G_s|\ge\rho T_s$. On $G_s$, $\mu\le C/(a\sqrt s)$ by (P2), Chebyshev's inequality bounds the measure of the high-amplitude set by $C\varkappa^{-6}s^{-3/2}$, and $\|\phi W\|\ge|z|\mu-\|\phi\|_3\|\Wc\|_6\ge ab-C\mu^{1/2}\ge ab/2$.
\end{proof}
\section{The window limit and the effective system}\label{sec:limit}
In this section we assume $(\mathrm H_2)$ and prove Theorem~\ref{thm:limit}. Write $r=s^{-1/2}$; the torus $\T_r$ of Section~\ref{sec:prelim} has volume $Vr^{-3}$.

\subsection{Exact rescaling}
\begin{lemma}[Exact rescaling]\label{lem:rescale}
For a solution of \eqref{eq:system} set, for $\tau\ge0$ and $y\in\T_r$,
\[
\begin{gathered}
U(\tau,y)=u(r\tau,ry),\quad\Phi(\tau,y)=r^{1/2}\phi(r\tau,ry),\quad\\
\cW(\tau,y)=rW(r\tau,ry),\quad\tilde b(\tau)=r\,z(r\tau),\quad\cW^\circ=\cW-\tilde b.
\end{gathered}
\]
Then, exactly,
\begin{align}
&U_{\tau\tau}-\Delta U=g^2\Phi^2\cW+\mathcal R_1,\qquad\Phi_{\tau\tau}-\Delta\Phi+m^2r^2\Phi+g^2\cW^2\Phi=-\mathcal R_2,\label{eq:resc1}\\
&V\tilde b''=-(1+r^4)\int_{\T_r}\big(g^2\Phi^2\cW+\mathcal R_1\big)\,dy,\label{eq:resc2}
\end{align}
where $\mathcal R_1=r^2R_1$ and $\mathcal R_2=r^{5/2}R_2$, evaluated at $(r^{-1/2}\Phi,r^{-1}\cW)$, satisfy
\begin{equation}\label{eq:rescR}
|\mathcal R_1|\le C\big(r\Phi^2+r^{1/2}|\Phi|^3\big),\qquad|\mathcal R_2|\le C\big(r^2|\Phi|+r|\Phi|^3+r|\Phi||\cW|+r^{1/2}\Phi^2|\cW|\big),
\end{equation}
and $E_u(r\tau)=r\,\cE_U(\tau)$ with $\cE_U=\frac12\int_{\T_r}(U_\tau^2+|\nabla U|^2)\,dy$. Moreover, for $\tau\le r^{-1}$,
\begin{equation}\label{eq:rescbounds}
\|\Phi\|_{L^6(\T_r)}\le C,\quad\|\nabla\Phi\|_2+\|\Phi_\tau\|_2\le2B_E,\quad\|\cW^\circ\|_{L^6(\T_r)}\le C\,r^{1/2},\quad|\tilde b'|\le D_0,\quad r^2N\le C,
\end{equation}
where $N=\|\Phi\|_{L^2(\T_r)}^2$, and $\tilde b(0)=r\vb_0$.
\end{lemma}
\begin{proof}
Substitute and use $\|f(r\,\cdot)\|_{L^p(dy)}=r^{-3/p}\|f\|_{L^p(dx)}$, (P1), (P3), \eqref{eq:H1} and \eqref{eq:H2}. For \eqref{eq:resc2}, (P6) gives $\tilde b''=r^3z''=-(1+s^2)r^6V^{-1}\int_{\T_r}F\,dy$ with $r^2F=g^2\Phi^2\cW+\mathcal R_1$, and $r^4s^2=1$: at this scale the zero mode has inertia of order one.
\end{proof}
The point of \eqref{eq:rescbounds} is that $\cW^\circ$ is $O(r^{1/2})$ in $L^6$ by the energy alone; its fast oscillations play no role.

\subsection{The effective system}
On $\Omega=\R^3$ or $\T_r$ the subsystem for $(\Phi,b)$ is locally well posed for $(\Phi_0,\Phi_1,b_0,b_1)\in H^1\times L^2\times\R^2$ by local Lipschitz continuity of $b^2\Phi$ and $bN$. To prove global existence, put $N=\int_\Omega\Phi^2$ and first use smooth data. Since $N'=2\int_\Omega\Phi\Phi_\tau$, testing the field equation by $\Phi_\tau$ and the scalar equation by $b'$ gives
\begin{equation}\label{eq:effectivebalance}
\begin{aligned}
 \frac{d}{d\tau}\frac12\int_\Omega(\Phi_\tau^2+|\nabla\Phi|^2)
   &=-\tfrac12g^2b^2N',\\
 \frac{d}{d\tau}\left(\tfrac12g^2b^2N\right)
   &=g^2bb'N+\tfrac12g^2b^2N',\\
 \frac{d}{d\tau}\left(\tfrac V2(b')^2\right)&=-g^2bb'N .
\end{aligned}
\end{equation}
The sum vanishes. Approximation on the local existence interval proves conservation of $\cH$ for energy data. We have $|b'|\le(2\cH/V)^{1/2}$ and
$|\sqrt{N(\tau)}-\sqrt{N(\sigma)}|\le\sqrt{2\cH}\,|\tau-\sigma|$, including at zeros of $N$. Thus the local solution extends to every finite time. Given $(\Phi,b)$, $U$ is determined by a linear wave equation since $\|b\Phi^2\|_2\le |b|N^{1/4}\|\Phi\|_6^{3/2}$. With $b$ prescribed, both wave equations have unit propagation speed.

\begin{lemma}[Stability on a finite window]\label{lem:stab}
Let $(\Phi,b,U)$ solve on $[0,L]\times\Omega$
\[
\Phi_{\tau\tau}-\Delta\Phi+g^2b^2\Phi=f_1,\qquad Vb''=-g^2bN+f_2,\qquad U_{\tau\tau}-\Delta U=g^2b\Phi^2+f_3,
\]
and let $(\Phi^e,b^e,U^e)$ solve \eqref{eq:ES}, with $U(0)=U^e(0)$, $U_\tau(0)=U^e_\tau(0)$, and put
\[
\delta_0=\|(\Phi-\Phi^e)(0)\|_{H^1}+\|\partial_\tau(\Phi-\Phi^e)(0)\|_2+|(b-b^e)(0)|+|(b'-b^{e\prime})(0)|.
\]
If $\|\Phi\|_{H^1},\|\Phi^e\|_{H^1}\le A$ and $|b|,|b^e|\le B$ on $[0,L]$, then
\[
\begin{gathered}
\sup_{\tau\le L}\Big(\|\Phi-\Phi^e\|_{H^1}+\|\partial_\tau(\Phi-\Phi^e)\|_2+|b-b^e|+|b'-b^{e\prime}|+\cE_{U-U^e}^{1/2}\Big)\\
\le C(A,B,L)\Big(\delta_0+\int_0^L\big(\|f_1\|_2+|f_2|+\|f_3\|_2\big)\,d\tau\Big).
\end{gathered}
\]
Here $\Omega=\R^3$ or $\Omega=\T_r$ with $0<r\le1$, and $C(A,B,L)$ does not depend on $r$.
\end{lemma}
\begin{proof}
The difference $\delta\Phi=\Phi-\Phi^e$ solves a wave equation with source $-g^2(b^e)^2\delta\Phi-g^2(b^2-(b^e)^2)\Phi+f_1$, and $|N-N^e|\le2A\|\delta\Phi\|_2$. In particular $|bN-b^eN^e|\le A^2|\delta b|+2AB\|\delta\Phi\|_2$, with $\delta b=b-b^e$. If $D$ is the sum of the first four terms inside the supremum, the wave energy inequality, integration of $\partial_\tau\delta\Phi$ in $L^2$ and the scalar equation give
\[
 D(\tau)\le C\delta_0+C\int_0^\tau \big(D(q)+\|f_1(q)\|_2+|f_2(q)|\big)\,dq .
\]
Apply Gronwall and then use the energy inequality for $U-U^e$ together with
\[
\|b\Phi^2-b^e(\Phi^e)^2\|_2\le|b-b^e|\|\Phi\|_4^2+B\|\delta\Phi\|_4\big(\|\Phi\|_4+\|\Phi^e\|_4\big).
\]
On $\T_r$ scaling from the fixed torus gives $\|f\|_6\le C(\|\nabla f\|_2+r\|f\|_2)$. Interpolation with $L^2$ gives a uniform $H^1\to L^4$ bound for $r\le1$. On $\R^3$ the homogeneous $L^6$ inequality suffices. Integrating the last display and adding $\int_0^L\|f_3\|_2$ proves the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:limit}}
Write $Q_s(L,Z)=s^{1/2}\sup_{D_s(Z)}\sup_{t\le Ls^{-1/2}}E_u=\sup_{D_s(Z)}\sup_{\tau\le L}\cE_U(\tau)$. Let $\zeta_0<\infty$ be a parameter, to be chosen in each application, and let $B=\zeta_0+(D_0+(2H_*/V)^{1/2})L$.

\emph{Step 1 (comparison for bounded $N$).} Let $d\in D_s(\infty)$ with $N(0)\le N_0$ and $|\tilde b(0)|\le\zeta_0$, and let $(\Phi^e,b^e,U^e)$ solve \eqref{eq:ES} on $\T_r$ with data $(\Phi,\Phi_\tau,\tilde b,\tilde b')(0)$. By Lemma~\ref{lem:rescale}, $(\Phi,\tilde b,U)$ satisfies the system of Lemma~\ref{lem:stab} with
\[
\begin{gathered}
f_1=-m^2r^2\Phi-g^2(2\tilde b\cW^\circ+(\cW^\circ)^2)\Phi-\mathcal R_2,\qquad f_3=g^2\Phi^2\cW^\circ+\mathcal R_1,\\
f_2=-g^2\int\Phi^2\cW^\circ-r^4g^2\int\Phi^2\cW-(1+r^4)\int\mathcal R_1.
\end{gathered}
\]
On $[0,L]$ we have $N^{1/2}\le N_0^{1/2}+2B_EL$ and $|\tilde b|\le B$; hence $\|\Phi\|_p\le C$ for $2\le p\le6$, with $C=C(N_0,\zeta_0,L)$ here and in the rest of this step. We claim that
\[
\|f_1\|_2+|f_2|+\|f_3\|_2\le C\,r^{1/2}.
\]
All terms with $\cW^\circ$ are controlled by $\|\cW^\circ\|_6\le Cr^{1/2}$ from \eqref{eq:rescbounds}:
\begin{gather*}
\|\tilde b\,\cW^\circ\Phi\|_2\le B\|\cW^\circ\|_6\|\Phi\|_3\le Cr^{1/2},\qquad\|(\cW^\circ)^2\Phi\|_2\le\|\cW^\circ\|_6^2\|\Phi\|_6\le Cr,\\
\|\Phi^2\cW^\circ\|_2\le\|\Phi\|_6^2\|\cW^\circ\|_6\le Cr^{1/2},\qquad\int\Phi^2|\cW^\circ|\le\|\Phi\|_{12/5}^2\|\cW^\circ\|_6\le Cr^{1/2}.
\end{gather*}
In particular $\|\Phi\cW\|_2+\|\Phi^2\cW\|_2+\int\Phi^2|\cW|\le C$. The terms in \eqref{eq:rescR} are estimated in the same way, the worst ones being $r^{1/2}|\Phi|^3$ and $r^{1/2}\Phi^2|\cW|$, 
and the terms with $m^2r^2$ and $r^4$ are smaller. For the scalar equation use also $\|\mathcal R_1\|_1\le C(rN+r^{1/2}\|\Phi\|_3^3)$. This proves the claim. At time zero the mean part of $\frac12\int s^{-2}v_t^2$ equals $\frac V2\tilde b'(0)^2$ exactly since $u_t(0)=0$. By \eqref{eq:H2}, $P(\phi,0)\le C(\phi^2+\phi^4)$. Integrating \eqref{eq:H1}, the integrated error in replacing $P$ by its leading term is bounded by
\[
 C\left(r^2N+r\|\Phi\|_4^4+r\int\Phi^2|\cW|+
 r^{1/2}\int|\Phi|^3|\cW|\right)\le Cr^{1/2},
\]
where the last integral is bounded by $\|\Phi\|_2\|\Phi^2\cW\|_2$. Thus at time zero
\[
\int_{\T^3}P\,dx=\frac{g^2}2\int_{\T_r}\Phi^2\cW^2\,dy+O(r^{1/2})=\frac{g^2}2\tilde b^2N+O(r^{1/2}).
\]
The fast waves and the mass term only add to $H$, so $\cH^e\le H+Cr^{1/2}\le H_*+Cr^{1/2}$; if $v_0$ and $v_1$ are constant, then $H=\cH^e+O(r^{1/2})$. Conservation of $\cH^e$ and the bounds following \eqref{eq:effectivebalance} now bound $\|\Phi^e\|_{H^1}$ and $|b^e|$ uniformly on this window. Lemma~\ref{lem:stab} gives
\begin{equation}\label{eq:comp}
\sup_{\tau\le L}\big|\cE_U(\tau)^{1/2}-\cE_{U^e}(\tau)^{1/2}\big|\le C(N_0,\zeta_0,L)\,r^{1/2}.
\end{equation}

\emph{Step 2 (from $\T_r$ to $\R^3$).} We claim: for every $\eps>0$ and $r\le r_\eps$, every solution of \eqref{eq:ES} on $\T_r$ with $\cH\le H$, $N(0)\le N_0$, $|b_0|\le\zeta_0$ satisfies
\[
\sup_{\tau\le L}\cE_U(\tau)\le\cV(L;H+\eps,|b_0|)+\eps ,
\]
with $r_\eps$ uniform for bounded $H$. In this step $|b|\le B_H:=\zeta_0+L\sqrt{2H/V}$ by conservation. The equations for $\Phi$ and $U$ are local, with unit speed, but $b$ couples to the whole of $\Phi$ through $N$. So we cut the torus open where $\Phi$ is small and check that $N$ hardly changes.

Let $\ell=10(L+1)$ and $e=\Phi_1^2+|\nabla\Phi_0|^2+\Phi_0^2$, so that $\int_{\T_r}e\le2H+N_0$. Among the translates of the period cell choose one, $\mathcal C$, for which the layer $\mathcal S$ of points within distance $\ell$ of $\partial\mathcal C$ carries at most the average:
\[
\int_{\mathcal S}e\le C\ell r(2H+N_0)=:\delta_r\longrightarrow0\qquad(r\to0).
\]
Let $\chi$ be a cut-off with $\chi=1$ in $\mathcal C$ at distance $\ge\ell/2$ from $\partial\mathcal C$, $\chi=0$ at distance $\le\ell/4$ and outside $\mathcal C$, $|\nabla\chi|\le C/\ell$. Consider on $\R^3$ the data $(\chi\Phi_0,\chi\Phi_1)$, and let $\Phi^\chi$, $U^\chi$ be the solutions of the two wave equations with these data and \emph{with the given function $b$ from the torus}. For $\tau\le L$, by finite speed of propagation, $\Phi^\chi=\Phi$ and $U^\chi=U$ at distance $\ge\ell/2+2L$ from $\partial\mathcal C$. The cut-off solution remains inside the cell because $\ell/4>L$.

It remains to estimate the layer. Let $S_a$ be the set of points of the cell within distance $a$ of its boundary, $d=\ell/2+2L$, and $a(q)=d+L-q$, so that $S_{a(q)+2}$ shrinks at unit speed and $S_{a(0)+2}\subset\mathcal S$. Let $Y=\Phi$ or $\Phi^\chi$. The energy inequality for $\frac12(Y_q^2+|\nabla Y|^2+Y^2)$ on this shrinking set, where the lower-order term $(1-g^2b^2)YY_q$ is absorbed by Gronwall's inequality, gives
\[
\int_{S_{a(q)+2}}\big(Y_q^2+|\nabla Y|^2+Y^2\big)(q)\,dy\le C\delta_r,\qquad 0\le q\le L;
\]
on the faces of the cell the flux cancels by periodicity for $\Phi$ and vanishes for $\Phi^\chi$. Cover $S_{a(q)}$ by unit cubes $Q\subset S_{a(q)+2}$ whose overlap is bounded by an absolute constant. Sobolev's inequality on each $Q$ gives
\[
\int_{S_{a(q)}}|Y|^4\le C\sum_Q\|Y\|_{H^1(Q)}^4\le C\Big(\sum_Q\|Y\|_{H^1(Q)}^2\Big)^2\le C\delta_r^2 .
\]
So the source $g^2bY^2$ is $O(\delta_r)$ in $L^2(S_{a(q)})$, and the energy inequality for $U$ and $U^\chi$ on $S_{a(q)}$ bounds their energies on $S_d$ by $C\delta_r^2$. Since the two solutions agree in the rest of the cell,
\[
|N^\chi(\tau)-N(\tau)|+|\cE_{U^\chi}(\tau)-\cE_U(\tau)|\le C(B_H,L,H,N_0)\,\delta_r .
\]
Hence $(\Phi^\chi,b,U^\chi)$ solves the system of Lemma~\ref{lem:stab} on $\R^3$ with $f_1=f_3=0$ and $|f_2|=g^2|b||N^\chi-N|\le C\delta_r$. The exact solution of \eqref{eq:ES} with the data $(\chi\Phi_0,\chi\Phi_1,b_0,b_1)$ has energy $\le H+C\delta_r$, because $\nabla\chi$ is supported in $\mathcal S$ and $\chi^2\le1$; so it is a competitor for $\cV(L;H+\eps,|b_0|)$, and by Lemma~\ref{lem:stab} its $\cE_U$ differs from that of $U^\chi$ by $o(1)$. This proves the claim.

\emph{Step 3 (large $N$ is negligible).} Let $d\in D_s(\infty)$ with $N(0)\ge N_0$, where $N_0^{1/2}\ge4B_EL$. Then $N^{1/2}(\tau)\ge N_0^{1/2}/2$ on $[0,L]$, and the energy forces $\tilde b$ to be small: since $\|\tilde b\Phi\|_{L^2(\T_r)}=|z|\mu\le C$ by (P2), $|\tilde b|\le CN^{-1/2}\le2CN_0^{-1/2}$. By (P4), after rescaling,
\[
\|g^2\Phi^2\cW+\mathcal R_1\|_2\le C|\tilde b|N^{1/4}+Cr^{1/2}\le C|\tilde b|^{1/2}(|\tilde b|N^{1/2})^{1/2}+Cr^{1/2}\le C(N_0^{-1/4}+r^{1/2}),
\]
and $\sup_{\tau\le L}\cE_U\le\frac12L^2C(N_0^{-1/4}+r^{1/2})^2$. The same bound holds for the effective system on $\R^3$ with $r^{1/2}$ omitted, if $N_0^{1/2}\ge2L\sqrt{2\cH}$, so that again $N^{1/2}\ge\frac12N_0^{1/2}$ on $[0,L]$. Indeed, $\|\Phi\|_6\lesssim\|\nabla\Phi\|_2$ there and $\|b\Phi\|_2\le(2\cH)^{1/2}/|g|$.

\emph{Step 4 (large zero mode).} If $|\tilde b(0)|\ge\zeta_0$, i.e.\ $|\vb_0|\ge\zeta_0s^{1/2}$ with $\zeta_0\ge KL$, Theorem~\ref{thm:up}(b) with $t_1=Ls^{-1/2}$ (for $s$ large) gives $\sup_{t\le t_1}E_u\le C(s^{-1/2}/\zeta_0+L^2s^{-1})$, i.e.\ $\sup_{\tau\le L}\cE_U\le C/\zeta_0+CL^2r$. This step is needed only for $\zeta=\infty$.

\emph{Step 5 (lower bound).} It suffices to consider effective data $(\Phi_0,\Phi_1,b_0,b_1)$ on $\R^3$ with $\Phi_0,\Phi_1\in C_c^\infty$, $\cH<H_*$ and $|b_0|<\zeta$ (or $b_0=0$ if $\zeta=0$). Indeed, multiplying arbitrary admissible data by $\lambda<1$ makes these inequalities strict; then approximate the two fields in $H^1\times L^2$, and let $\lambda\uparrow1$. By Lemma~\ref{lem:stab} the output changes by $o(1)$ in each step. For $s$ large define PDE data by
\[
\begin{gathered}
\phi_0=r^{-1/2}\Phi_0\big((x-x_0)/r\big),\quad\phi_1=r^{-3/2}\Phi_1\big((x-x_0)/r\big),\\
\quad v_0\equiv b_0/r,\quad v_1\equiv b_1/r^2,\quad u_0=u_1=0.
\end{gathered}
\]
Then $W(0)\equiv b_0/r$, $\cW^\circ(0)=0$, $H=\cH+O(r^{1/2})\le H_*$ by Step 1, because $v_0,v_1$ are constant and $\cH<H_*$, $\|\phi_0\|_2=rN(0)^{1/2}\le M_*$ and $|\vb_0|=|b_0|/r\le Z(s)$ for $s$ large. The rescaled data are exactly $(\Phi_0,\Phi_1,b_0,b_1)$ on $\T_r$, up to translation. For the full-space coefficient $b$, finite propagation keeps the two wave fields inside a single period cell through time $L$ for small $r$. Periodisation therefore preserves $N$ and the output energy. The same $b$ solves the periodic scalar equation, so uniqueness identifies the periodic solution. By \eqref{eq:comp} with $\zeta_0=|b_0|$, $\liminf_sQ_s(L,Z)\ge\sup_{\tau\le L}\cE_U(\tau)$. Taking the supremum gives $\liminf_sQ_s\ge\cV(L;H_*,\zeta)$.

\emph{Step 6 ($\cV(L;\cdot,\cdot)$ is right-continuous).} First, $\cV(L;H,\zeta)<\infty$ for $\zeta<\infty$, because $|b|\le\zeta+L\sqrt{2H/V}$ and $|b|\|\Phi\|_4^2\le|b|^{1/2}(|b|\sqrt N)^{1/2}\|\Phi\|_6^{3/2}\le C$. Let $H>0$, $\zeta<\infty$, $\eps,\delta\in(0,1)$, and choose $N_0$ by Step 3 for the energy $H+1$. Take effective data with $\cH\le H+\delta$, $|b_0|\le\zeta+\delta$. If $N(0)\ge N_0$, then $\sup_{\tau\le L}\cE_U\le\eps$ by Step 3. If $N(0)\le N_0$, multiply the data by $\lambda=(H/(H+\delta))^{1/2}$ and then move $b_0$ into $[-\zeta,\zeta]$. The first operation multiplies the quadratic part of $\cH$ by $\lambda^2$ and the quartic part by $\lambda^4$, the second does not increase $\cH$; so the new data are admissible for $\cV(L;H,\zeta)$. The data have changed by $O(\delta)$, with a constant depending on $N_0,H,\zeta$, and Lemma~\ref{lem:stab} gives
\[
\cV(L;H+\delta,\zeta+\delta)\le\max\Big\{\eps,\big(\cV(L;H,\zeta)^{1/2}+C(N_0,H,\zeta,L)\,\delta\big)^2\Big\}.
\]
Let $\delta\to0$ and then $\eps\to0$.

\emph{Step 7 (upper bound and conclusion).} Let $\eps,\delta\in(0,1)$, and choose $N_0$ by Step 3 so that data with $N(0)\ge N_0$ contribute at most $\eps$ for $s$ large. Suppose first $\zeta<\infty$. Then $|\tilde b(0)|\le\zeta+\delta$ for $s$ large, and Steps 1 and 2 with $\zeta_0=\zeta+1$ (use tolerance $\min(\delta/2,\eps)$ in Step 2 and initial energy error below $\delta/2$) together with $\cH^e\le H_*+o(1)$ give
\[
Q_s(L,Z)\le\cV(L;H_*+\delta,\zeta+\delta)+2\eps\qquad\text{for }s\ge s(\eps,\delta).
\]
If $\zeta=\infty$, choose in addition $\zeta_0$ by Step 4 so that data with $|\tilde b(0)|\ge\zeta_0$ contribute at most $\eps$ for $s$ large; then the same bound holds with $\zeta+\delta$ replaced by $\zeta_0$.

Letting $s\to\infty$, then $\delta\to0$ (by Step 6), then $\eps\to0$ gives $\limsup_sQ_s\le\cV(L;H_*,\zeta)$. For $\zeta=\infty$ the same argument at the fixed value $\zeta_0$ gives $\limsup_sQ_s\le\cV(L;H_*,\zeta_0)+2\eps\le\cV(L;H_*,\infty)+2\eps$, while $D_s(\zeta's^{1/2})\subset D_s(Z(s))$ for $s$ large and Step 5 give $\liminf_sQ_s\ge\cV(L;H_*,\zeta')$ for every $\zeta'<\infty$. Since every $b_0$ is finite, $\cV(L;H_*,\infty)=\sup_{\zeta'}\cV(L;H_*,\zeta')$, so the limit is $\cV(L;H_*,\infty)$; it is finite by Theorem~\ref{thm:phase}(b). This proves (a), and (b) is read off from the definition \eqref{eq:varprob}, whose only model parameter for fixed $L,H_*,\zeta,V$ is $g$. Part (c) is Proposition~\ref{prop:scaling}. \qed

\subsection{Scaling and the universal function}
\begin{proposition}\label{prop:scaling}
Let $\hat b=gb$, $\hat\Phi=gV^{-1/2}\Phi$, $\hat U=gV^{-1}U$. Then \eqref{eq:ES} becomes the parameter-free system
\[
\hat U_{\tau\tau}-\Delta\hat U=\hat b\hat\Phi^2,\qquad\hat\Phi_{\tau\tau}-\Delta\hat\Phi+\hat b^2\hat\Phi=0,\qquad\hat b''=-\hat b\|\hat\Phi\|_2^2,
\]
with $\cH=(V/g^2)\hh$, $\hh=\frac12\int(\hat\Phi_\tau^2+|\nabla\hat\Phi|^2+\hat b^2\hat\Phi^2)+\frac12\hat b'^2$, and $\cE_U=(V^2/g^2)\cE_{\hat U}$. The normalized system is invariant under
\[
(\hat\Phi,\hat b,\hat U)(\tau,y)\mapsto\big(\lambda^{-5/2}\hat\Phi,\ \lambda^{-1}\hat b,\ \lambda^{-4}\hat U\big)(\tau/\lambda,y/\lambda),\qquad\lambda>0,
\]
which multiplies $\hh$ by $\lambda^{-4}$, $\cE_{\hat U}$ by $\lambda^{-7}$ and the window by $\lambda$. Consequently, with $\hat v(\ell)$ the value of the normalized problem with $\hh\le1$, $\hat b(0)=0$ and window $\ell$,
\[
\cV(L;H,0)=|g|^{3/2}V^{1/4}H^{7/4}\,\hat v\big((g^2H/V)^{1/4}L\big).
\]
Moreover $\hat v$ is nondecreasing, $\hat v(\ell)\le C\ell^3$ for all $\ell$, and $\hat v(\ell)\ge c\ell^3$ for $\ell\le\ell_0$, with absolute constants.
\end{proposition}
\begin{proof}
The changes of variables are invertible. The field derivatives in $\hh$ scale by $\lambda^{-7/2}$, and those of $\hat U$ by $\lambda^{-5}$, with volume factor $\lambda^3$. The scalar kinetic term scales by $\lambda^{-4}$ as required. If $h=g^2H/V$, take $\lambda=h^{1/4}$ to send the budget to one and the window to $\lambda L$. Undoing the output scaling gives $(V^2/g^2)h^{7/4}\hat v(\lambda L)$, as claimed.

Here is a direct proof of both bounds in the normalized system, suppressing hats. Monotonicity follows by enlarging the observation interval. If $b(0)=0$ and the budget is one, then $|b(\tau)|\le\sqrt2\,\tau$, $|b|\|\Phi\|_2\le\sqrt2$ and $\|\Phi\|_6\le C$. Thus
\[
 \|b\Phi^2\|_2\le |b|^{1/2}(|b|\|\Phi\|_2)^{1/2}\|\Phi\|_6^{3/2}\le C\tau^{1/2}.
\]
Integrate and square to obtain the upper bound for every $\ell$.

For the lower bound fix a nonzero real $f\in C_c^\infty(B_1)$ and $\beta>0$ with $\|\nabla f\|_2^2+\beta^2\le2$. Take
$\Phi_0=R^{-1/2}f(y/R)$, $\Phi_1=0$, $b(0)=0$, $b'(0)=\beta$, and $R=\theta/\ell$. These data have energy at most one. For $q\le\ell\le R$,
$\|\Phi(q)\|_2\le R\|f\|_2+\sqrt2 q\le CR$.
The scalar equation gives $|b''(q)|\le CqR^2$, hence
$|b(q)-\beta q|\le Cq^3R^2\le C\theta^2 q$.
Fix $\theta>0$ small so that $b(q)\ge\beta q/2$.

Test $U_\tau(\ell)$ against $\psi_R=h_0(y/R)$, where $h_0$ is smooth, compactly supported and equal to one on $B_1$. With $\Psi=\cos((\ell-q)|D|)\psi_R$ one has $\|\Psi\|_3\le CR$ by interpolation between $L^2$ and homogeneous Sobolev $L^6$, and $\|\Psi-\psi_R\|_2\le C\ell^2 R^{-1/2}$. Consequently
\[
 \left|\langle\Phi(q)^2,\Psi\rangle-R^2\|f\|_2^2\right|
 \le \|\Phi(q)-\Phi_0\|_2\|\Phi(q)+\Phi_0\|_6\|\Psi\|_3
 +\|\Phi_0^2\|_2\|\Psi-\psi_R\|_2
 \le C(\ell R+\ell^2).
\]
Since $\ell/R=\ell^2/\theta$, for sufficiently small $\ell$ the inner product is at least $cR^2$. Duhamel's formula then gives $\langle U_\tau(\ell),\psi_R\rangle\ge c\ell^2R^2$. Dividing its square by $2\|\psi_R\|_2^2$ gives $c\ell^4R=c\theta\ell^3$, as required.
\end{proof}

\begin{remark}[Numerical values]\label{rem:vhatnum}
For radial data of the form $\hat\Phi_0=A\,e^{-|y|^2/w^2}\cos(\varkappa|y|/w)$, $\hat\Phi_1=B\,e^{-|y|^2/w^2}\cos(\varkappa|y|/w)$, $\hat b_0=0$, optimised over $(w,\varkappa,A,B,\hat b_1)$ under $\hh=1$ (a second-order leapfrog scheme on three grids), we find that $\sup_{\tau\le\ell}\cE_{\hat U}$ reaches the following values.
\begin{center}
\begin{tabular}{c|ccccccccc}
$\ell$ & $0.125$ & $0.25$ & $0.5$ & $1$ & $2$ & $4$ & $8$ & $16$ & $32$\\\hline
$10^3\times$ value & $0.0092$ & $0.0735$ & $0.577$ & $3.71$ & $10.1$ & $12.2$ & $21.0$ & $21.3$ & $21.4$\\
$w$ & $21.4$ & $10.7$ & $5.4$ & $3.2$ & $2.5$ & $1.8$ & $2.7$ & $2.8$ & $3.5$
\end{tabular}
\end{center}
For small $\ell$ the values are close to $4.7\times10^{-3}\ell^3$. The last three values are close to $0.021$ within this family. In contrast, $\hat v$ is unbounded~\cite[Theorem~1.2]{PaperII}; the data used there are non-radial and spread out as $\ell$ grows.
\end{remark}

\begin{remark}[Near-extremal data]\label{rem:extremal}
Compactness of maximising sequences modulo translations is open. For a fixed window with positive limiting output, Step 3 bounds $N(0)$. For large $|b_0|$ the upper bound $C/|b_0|$ transfers from Step 4 to each compactly supported effective datum by Step 5, using a fixed larger energy budget to ensure strict slack. Approximation with $b_0$ unchanged extends this bound to all energy data. Thus $b_0$ is bounded along such sequences.

For Fourier projections on $\R^3$, Bernstein's inequality and dyadic summation give, uniformly in time on the window,
\[
 \|\Phi_{\le\delta}\|_4\lesssim\delta^{3/4}\|\Phi\|_2,\qquad
 \|\Phi_{>K}\|_4\lesssim\sum_{2^j\gtrsim K}2^{-j/4}\|\nabla\Phi_j\|_2
 \lesssim K^{-1/4}\|\nabla\Phi\|_2 .
\]
Here smooth cutoffs may be used. Since $\sqrt{2\cE_U(\tau)}\le g^2\int_0^\tau |b|\|\Phi\|_4^2$, positive output forces a positive $L^4$ norm in a fixed intermediate band at some time, after choosing $\delta$ small and $K$ large. This leaves open splitting into spatially distant profiles coupled through the same $b$.
\end{remark}

\begin{remark}[Uniformity of the comparison]\label{rem:convassump}
Estimate \eqref{eq:comp} gives uniform convergence of $s^{1/2}E_u(\tau s^{-1/2})-\cE_{U^e}(\tau)$ to zero on each fixed $[0,L]$ for families with \emph{both} $N(0)$ and $|\tilde b(0)|$ uniformly bounded. Here $U^e$ lives on the corresponding expanding torus. The energy square roots are bounded by Step 1 and the effective wave estimate, so the comparison also holds for the energies. The constants depend on $L$ through Gronwall's inequality.
\end{remark}

\begin{remark}[The case $\alpha<2$]\label{rem:alphalimit}
For $\frac43<\alpha<2$ the natural scale is $r=s^{-\omega}$, with $\phi=r^{-1/2}\Phi$, $u=r^{2/\alpha-1}U$, $W=r^{-2/\alpha}\cW$ and $E_u=r^{4/\alpha-1}\cE_U$, and the formal effective system is
\[
U_{\tau\tau}-\Delta U=\kappa[b]\Phi^2,\qquad\Phi_{\tau\tau}-\Delta\Phi+g^2|b|^\alpha\Phi=0,\qquad Vb''=-\kappa[b]\|\Phi\|_2^2 .
\]
The function $b\mapsto[b]$ is only H\"older continuous at $0$, so Lemma~\ref{lem:stab} does not apply as it stands. We expect a window limit but have not proved it.
\end{remark}

\section{Other geometries}\label{sec:geom}
In this section $P=\frac12g^2\phi^2W^2$ is the model potential, so $F=g^2\phi^2W$; we state the results here only for this potential. The proof of Theorem~\ref{thm:up}(a) uses three ingredients: the coupling potential is nonnegative and controls $\|\phi W\|_2$; the Sobolev embedding; and the bound (P3) on $z'$, whose constant $D_0s\asymp s/\sqrt V$ reflects the finite inertia $V/s^2$ of the zero mode. Here we vary the geometry.

\subsection{One and two dimensions}
Consider \eqref{eq:system} on $\T^d=(\R/2\pi\Z)^d$, $d\in\{1,2\}$, with the data class $D^{(d)}_s(Z)$ defined by \eqref{eq:class}. Lemma~\ref{lem:gwp} and its proof hold unchanged, since $H^1(\T^d)\hookrightarrow L^6$. In this subsection $V=(2\pi)^d$, and the constants are those of $\T^d$.
\begin{proposition}\label{prop:lowdim}
For $d\in\{1,2\}$ there is $C$ depending only on $(d,g,m,H_*,M_*)$ such that for all $s\ge1$ and $Z\in[0,\infty]$, all data in $D^{(d)}_s(Z)$ and $0\le t\le1$,
\[
E_u(t)\le Ct^2.
\]
\end{proposition}
\begin{proof}
(P1), (P3) and (P5) hold as before. Now $H^1\hookrightarrow L^p$ for all $p<\infty$, so $|z|\mu\le\|W\phi\|_2+\|\Wc\|_4\|\phi\|_4\le C$. The difference to $d=3$ is that $\|\phi\|_4^2\le C\mu\|\phi\|_{H^1}\le C\mu$ (Ladyzhenskaya's inequality for $d=2$), with the full power of $\mu$. Hence $\|F\|_2\le C|z|\|\phi\|_4^2+C\|\phi\|_8^2\|\Wc\|_4\le C|z|\mu+C\le C$.
\end{proof}
For the model potential the order $t^2$ is attained on $0<t\le C_1/s$ for large $s$. For $st\le\delta$ take $\phi_0=A$, $v_0=\eps\cos x_1$ and zero velocities, with $A,\eps>0$ small. The limiting fast solution is $\eps\cos x_1\cos(\sqrt{1+g^2 A^2}\,\sigma)$, so $\|I(\sigma)\|_2\gtrsim\sigma$ for small $\delta$. For $\delta\le st\le C_1$, use $v_0=0$, $v_1=\beta s$ with a small fixed $\beta>0$. Then $I(\sigma)=\beta(1-\cos(|g|A\sigma))$ and choosing $|g|AC_1\le1$ gives a positive lower bound. The fast-time comparison leading to \eqref{eq:shortI} uses only the $H^1$ embedding into $L^6$ and holds in both dimensions. Larger times remain open.

\subsection{The whole space}
On $\R^3$ there is no zero mode. The fast field may approach a constant $Z$ at infinity; we consider data with
\[
u_0=u_1=0,\qquad v_0-Z\in L^6(\R^3),\ \nabla v_0\in L^2,\qquad H\le H_*,\qquad\|\phi_0\|_2\le M_*,\qquad|Z|\le Z_{\max},
\]
where $H$ is \eqref{eq:energy} on $\R^3$. Work with $v-Z\in\dot H^1\hookrightarrow L^6$ and $v_t\in L^2$, retaining $H^1\times L^2$ for the other fields. For fixed $Z$ expand the model nonlinearities in $W=Z+(v-Z)-u$. Cubic products lie in $L^2$ by $L^6$ bounds, quadratic products involving $\phi$ use $L^3$ for one $\phi$ factor and $L^6$ for the other factor, and the linear term uses $\phi\in L^2$. Factoring differences gives local Lipschitz continuity in these spaces. Energy conservation by approximation and the finite-time $L^2$ bounds for $u,\phi$ give global continuation.
\begin{proposition}\label{prop:R3}
There is $C$ depending only on $(g,m,H_*,M_*)$ such that for all $s\ge1$, all such data and $0\le t\le1$,
\[
E_u(t)\le Ct^2(1+|Z|).
\]
\end{proposition}
\begin{proof}
Put $\tilde W=W-Z$. Then $\|\tilde W\|_6\le C(\|\nabla u\|_2+\|\nabla v\|_2)\le C$ for all $t$: the constant $Z$ is not a dynamical variable, as its inertia is infinite. As in (P2), $|Z|\mu\le C$, and as in (P4), $\|F\|_2\le C|Z|\mu^{1/2}+C\le C(1+|Z|^{1/2})$. Now use (P5).
\end{proof}
Compared with Theorem~\ref{thm:up}(a) for $\alpha=2$, the term $st^3$ is absent. The mechanism of Proposition~\ref{prop:st3} has no analogue on $\R^3$: a component of $v$ of wavelength $R$ acts like a zero mode during time $t$ only if $R\gtrsim st$, and its energy $\gtrsim Z_{\rm eff}^2R$ then forces $Z_{\rm eff}\lesssim(st)^{-1/2}$.

\begin{remark}[Dimension count]\label{rem:dims}
On $\T^d$ the rescaling of Lemma~\ref{lem:rescale} with $\phi=r^{-(d-2)/2}\Phi$, $u=r^{3-d}U$, $W=r^{-1}\cW$ leaves the energy of $\phi$ (up to the mass term), the interaction energy and, for $r=s^{-1/2}$, the kinetic energy of the zero mode invariant, while $\|\nabla\Wc\|_2^2=r^{d-4}\|\nabla\cW^\circ\|_2^2$, so that $\cW^\circ$ is negligible only for $d<4$. The zero-mode equation again forces $r=s^{-1/2}$, independently of $d$, and $E_u=r^{4-d}\cE_U$. The two concentration mechanisms of Section~\ref{sec:lower} give, with the same constraints $t\lesssim r$ and $srt\lesssim1$,
\[
\Lambda_d(t,Z)=t^2+s^{d-2}t^d+t^2\min(Z,1/t)^{d-2}\qquad\text{(formal)}.
\]
Each concentration term is written only where its profile fits: $st\gtrsim1$ for the velocity term and $\min(Z,1/t)\gtrsim1$ for the initial displacement term. Omit a term outside its range, in particular the last term at $Z=0$. For $d=1,2$ the last two terms are $\lesssim t^2$ in the range where the profiles fit into the torus, in agreement with Proposition~\ref{prop:lowdim}. For $d=3$ this is $\Lambda$ with $\alpha=2$. For $d=4$, where the quartic potential is energy-critical, it gives transfer of order one at $t\asymp s^{-1/2}$.
\end{remark}

\section{Open problems}\label{sec:discussion}
\begin{enumerate}[label=(\arabic*)]
\item \emph{Longer windows.} What is the sharp order on a fixed interval $[0,T]$ for $\alpha=2$, and what is the growth of $\hat v$? It is known that $c\,\ell^{1/2}\le\hat v(\ell)\le C\ell^3$ for $\ell\ge1$ (Remark~\ref{rem:companion} and Proposition~\ref{prop:scaling}).
\item \emph{Maximisers.} Does \eqref{eq:varprob} have a maximiser, and what does it look like, in particular for large $\ell$ (Remark~\ref{rem:extremal})?
\item \emph{Other potentials.} Does the window limit exist for $\frac43<\alpha<2$ (Remark~\ref{rem:alphalimit}), and does the exponent $(4-\alpha)/(\alpha+2)$ persist for $2<\alpha<4$ (Remark~\ref{rem:regimes}(i))? For $\alpha\le\frac43$, what is the order of $E_s(t;Z)$ for $t\gg s^{-1}$?
\item \emph{Large zero mode.} Is the term $t_1^2$ in Theorem~\ref{thm:up}(b) attained?
\end{enumerate}

\section*{Declarations}
\emph{Code availability.} The scripts behind the numerical tables are provided as ancillary files (\texttt{vhat\_radial.py}, \texttt{radial\_class.py}). No proof depends on these computations.

\emph{Use of AI tools.} The proofs, the text and the programs were produced primarily by large language models (Anthropic Claude and OpenAI ChatGPT), over many rounds of revision directed by the author, who posed the questions and set the goals. A draft revision by Google Gemini was also consulted. The arguments were checked repeatedly by separate AI agents. No human has checked the proofs, and no specialist has reviewed them yet. There is no formal verification in a proof assistant. The author takes responsibility for the content.

\emph{Funding and competing interests.} This work received no external funding. The author declares no competing interests.

\emph{Acknowledgements.} This paper is part of AVEN, a research project initiated and directed by the author. The name was proposed by ChatGPT in a discussion with the author on 1 October 2026. The model grew out of questions about the early universe; the paper makes no cosmological claim.

\end{document}